\documentclass[11pt]{article}
\usepackage[hmargin=0.93in,vmargin=0.7in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,xcolor}
\usepackage{booktabs,tabularx}

\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{appendixlemma}{Lemma}[section]
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\U}{\mathsf U}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Tr}{\operatorname{Tr}}

\title{On the Meka and Zuckerman Conjecture}

\author{{Shiva Kintali}\footnote{Email: \texttt{shiva.kintali@gmail.com}\ \ \ \ \ Homepage: \href{https://shivakintali.github.io/}{\nolinkurl{shivakintali.github.io}}  }}

\date{November 19, 2026}

\begin{document}
\maketitle

\begin{abstract}
Meka and Zuckerman conjectured that the bitwise XOR of two independent words, one uniform on a small-bias set and the other from a generator that fools linear sums modulo three, fools width-three read-once permutation branching programs. We refute the conjecture using a single generator for both summands.

For all sufficiently large $N$ and every $2^{-cN}\le\delta\le1/2$, where $c>0$ is an absolute constant, our generator uses $O(\log(N/\delta))$ seed bits, samples uniformly from a $\delta$-biased set, and fools linear sums modulo three with error $\delta$. A deterministic algorithm computes each output bit in time polynomial in $N$ and $1/\delta$ and workspace $O(\log(N/\delta))$. An ordered width-three permutation branching program accepts the XOR of every pair of outputs and accepts a uniform $N$-bit word with probability $1/3+O(1/N)$. A Fourier bound shows that a constant gap for the XOR of two independent $\delta$-biased words requires $\log(1/\delta)=O(N)$.
\end{abstract}

\noindent {\bf Use of AI}: The author discovered the counterexample with Codex.

\section{Introduction}

An \emph{ordered width-three permutation branching program} has three states, a start state, and a set of accepting states. It reads $x_1,\ldots,x_N$ in order, applying at step $j$ the permutation indexed by $x_j$ from a pair specified for that step. It accepts if the final state belongs to the accepting set. For example, adding $c_jx_j$ at step $j$ on $\F_3$, starting at $0$ and accepting at $u$, tests $c\cdot x=u$. The same construction on two states, with a third state fixed, tests binary parity. These are instances of Meka and Zuckerman's read-once model~\cite[Section~2]{mz}.

\paragraph{Bias and modular tests.}\label{sec:intro-conv}
Write $\U_k$ for a uniform $k$-bit word, $\wt(x)$ for the Hamming weight of $x$, and $\omega=e^{2\pi i/3}$. All logarithms are base two. The \emph{discrepancy} of a test $f$ with $|f|\le1$ on $X\in\{0,1\}^N$ is $|\E f(X)-\E f(\U_N)|$. The binary characters are $(-1)^{a\cdot x}$ for $a\in\F_2^N$, and the ternary phases are $\omega^{c\cdot x}$ for $c\in\F_3^N$.

A random word $X\in\{0,1\}^N$ is \emph{$\delta$-biased} if $|\E(-1)^{a\cdot X}|\le\delta$ for every nonzero $a\in\F_2^N$. A set is $\delta$-biased if its uniform law is. This is the Fourier normalization of small bias~\cite{nn}. For a nonzero $a$ and either $v\in\F_2$, the deviation $|\Pr[a\cdot X=v]-1/2|$ is half the character bias $|\E(-1)^{a\cdot X}|$. Thus a $\delta$-biased set is $\varepsilon$-biased in the sense of~\cite[Definition~1.1 with $G=\mathbb Z_2$]{mz} whenever $\varepsilon\ge\delta/2$.

We say that $X$ \emph{fools linear sums modulo three with error $\delta$} if, computing the dot products over $\F_3$,
\begin{equation}\label{eq:pbg}
 \big|\Pr[c\cdot X=u]-\Pr[c\cdot\U_N=u]\big|\le\delta
 \qquad\text{for all }c\in\F_3^N,\ u\in\F_3.
\end{equation}
The comparison law is the residue of the same sum on independent fair bits. The case $c=0$ has zero discrepancy, so \eqref{eq:pbg} for $G(\U_r)$ is exactly the pseudorandom bit generator ($\delta$-PBG) property with error $\delta$ for $\F_3$ in~\cite[Definition~1.2]{mz}.

\paragraph{Meka and Zuckerman Conjecture~\cite{mz}.}
Let $G_1,G_2:\{0,1\}^r\to\{0,1\}^N$, with $G_1$ sampling uniformly from an $\varepsilon$-biased set in their normalization and $G_2$ an $\varepsilon$-PBG for $\F_3$. The conjecture asserts that $G_1(S_1)\oplus G_2(S_2)$ fools width-three read-once permutation branching programs for independent uniform seeds $S_1,S_2$. It leaves the error of the XOR unspecified.

\begin{samepage}
\begin{theorem}[Two independent copies]\label{thm:iid}
There is an absolute constant $c>0$ such that the following holds for all sufficiently large $N$ and all $\delta$ with $2^{-cN}\le\delta\le1/2$. There is an injective map $G:\{0,1\}^r\to\{0,1\}^N$ with $r=O(\log(N/\delta))$ such that $G(\U_r)$ is uniform on a $\delta$-biased set and $X=G(\U_r)$ satisfies \eqref{eq:pbg}. Moreover, there is an ordered width-three permutation branching program $B$ with a single accepting state (the reflection program of Section~\ref{sec:existence} with blocks of length two) such that
\[
 B(G(s)\oplus G(t))=1\quad\text{for all seeds }s,t\in\{0,1\}^r,\qquad
 \left|\Pr[B(\U_N)=1]-\tfrac13\right|\le \frac{2}{3N}.
\]
Given $N$, $\lceil\log_2(1/\delta)\rceil$, a seed and a coordinate, the corresponding output bit of $G$ is computable in time polynomial in $N$ and $1/\delta$ and in workspace $O(\log(N/\delta))$.
\end{theorem}
\end{samepage}

Set $G_1=G_2=G$ and $\varepsilon=\delta$. Injectivity gives uniform sampling from the image of $G$, and the bias and modular bounds meet the conjecture's hypotheses. With independent uniform seeds, the XOR has acceptance gap at least $2/3-2/(3N)$.

The same gap applies to the group-product formulation in~\cite[Section~1]{mz}. Our program uses the identity on zero bits and $g_j\in S_3$ on $x_j=1$. Each $g_j$ is the identity or an involution. It accepts when the product of the selected permutations fixes $0$. Reversing the composition order inverts the product, and a permutation and its inverse fix the same states.

\paragraph{The Reingold--Vadhan question.}
Reingold and Vadhan asked whether there is a constant $C>0$ such that the XOR of two independent draws from every $N^{-C}$-biased source fools one-way polynomial-size branching programs~\cite[Question~1.2]{lv}. Theorem~\ref{thm:iid} gives a negative answer already at width three. For each fixed $C>0$, set $\delta=N^{-C}$, which is in the theorem's range for all sufficiently large $N$. The XOR of two independent draws from the resulting source has the acceptance gap above against an ordered permutation program with three states. The earlier support-membership argument of Chen and Zuckerman, reported by Lee and Viola~\cite[discussion after Theorem~1.4]{lv}, gives a polynomial-width bound with an exponent depending on $C$, and the three-state permutation bound above is independent of $C$.

The XOR retains the two linear-test guarantees. For independent copies $X,X'$ of the output, each nonconstant binary character has mean $\E(-1)^{a\cdot(X\oplus X')}=(\E(-1)^{a\cdot X})^2$, so the XOR is $\delta^2$-biased. For a ternary residue test, fix $X'=y$. The identity $x_j\oplus y_j=y_j+(1-2y_j)x_j$ changes the signs of some coefficients and shifts the tested residue. Applying \eqref{eq:pbg} to this new test compares $X\oplus y$ to $\U_N\oplus y$, which is uniform. Averaging over $y$ preserves the error bound $\delta$.

{\em Meka and Zuckerman Conjecture} proposed a way to turn short-seed generators for modular sums into a short-seed generator for width-three permutation programs, the first width at which permutations can fail to commute. Theorem~\ref{thm:iid} shows that the two modular guarantees are insufficient for the XOR construction, even at exponentially small error. The broader goal is an explicit pseudorandom generator with seed length $O(\log(Tw/\varepsilon))$ that changes the acceptance probability from its value on uniform input by at most $\varepsilon$ for every length-$T$, width-$w$ read-once branching program. Width three is a test case for controlling the effect of transition order at this seed length.

\paragraph{Proof overview.}
Sections~\ref{sec:existence}--\ref{sec:isotropic} give the complete proof of Theorem~\ref{thm:iid}, and Section~\ref{sec:extensions} and Appendix~\ref{app:extensions} give refinements.

Our construction starts with a small-bias set $D\subseteq\{0,1\}^n$ whose pairwise Hamming distances are divisible by three. For a word $Z\in D$, the parity of the $i$th encoded pair is $Z_i\oplus Z_{i+1}$, with $Z_{n+1}=0$. The first bits of the pairs are independent fair bits, sampled independently of $Z$. Averaging over these bits lets the bias of $Z$ control every product of one-bit tests of modulus at most one, including binary characters and ternary phases. The decoded word consists of suffix XORs of the pair parities. The program accepts when the decoded word has Hamming weight divisible by three. The decoder is binary linear, so on the XOR of two encodings the weight is $\wt(Z\oplus Z')$, a multiple of three. Section~\ref{sec:existence} proves both properties.

Section~\ref{sec:iid} shows how to complete the generator with padding and an injective tag, given an enumerable family containing a suitable $D$. Section~\ref{sec:isotropic} constructs this family from the binary sections $D=H\cap\{0,1\}^n$ of ternary subspaces $H$ whose vectors are pairwise orthogonal. Orthogonality gives the distance property for every candidate, and a moment bound guarantees a candidate with exponentially small bias.

\paragraph{Relation to prior work.}
Meka and Zuckerman~\cite[Theorem~1.6]{mz} give a constant-bias set $S$ whose XOR sumset satisfies a nontrivial ternary linear relation. Lee and Viola~\cite[Theorem~1.4(iv)]{lv} obtain an analogous relation at bias $n^{-\Omega(1)}$. These relations give a ternary residue test with discrepancy at least $1/2$ on the respective XOR laws. Indeed, the relation holds for every pairwise XOR, whereas under fair bits a coordinate with nonzero coefficient gives a conditional acceptance probability of at most $1/2$. By the fixed-XOR argument above, the source in each example must itself have discrepancy at least $1/2$ on some ternary residue test.

Section~\ref{sec:lee-viola} shows that combining the Lee--Viola source with the pair encoding and a nonuniform table gives an identical-copy counterexample at a fixed inverse-polynomial error. Theorem~\ref{thm:iid} supplies a deterministic evaluation algorithm and covers the full stated error range down to $2^{-cN}$.

Krak~\cite[Section~1.2]{krak} writes his generator for linear sums modulo six as the XOR of a small-bias distribution and a source for linear sums modulo three. The group for those sums is $\mathbb Z_6\cong\mathbb Z_3\times\mathbb Z_2$. In the semidirect product $S_3\cong\mathbb Z_3\rtimes\mathbb Z_2$, an element of order two conjugates each translation to its inverse. This sign reversal is the mechanism used by the reflection program.

\paragraph{Further results.}
Section~\ref{sec:extensions} gives three further results, with proofs of the extensions in Appendix~\ref{app:extensions}.
\begin{itemize}
\item \emph{Precision.} For any two independent $\delta$-biased sources, a constant distinguishing gap requires $\delta=\Omega(2^{-N/4})$. Thus Theorem~\ref{thm:iid} attains the optimal order of growth of $\log(1/\delta)$ in $N$.
\item \emph{Polynomial tests.} Theorem~\ref{thm:poly-iid} gives inverse-polynomial error for fixed-degree polynomial residue tests modulo any fixed $q$, on an individual draw and on the XOR of two independent draws. The error can be exponentially small for these two guarantees when $q$ is odd or the degree is one. For degree two and $q\equiv2\pmod4$, the theorem gives exponentially small error for the XOR.
\item \emph{Different summands.} Theorem~\ref{thm:different} gives a simpler construction with two different generators at error $2^{-c_0\sqrt N}$. The support constraints of that construction force $\log(1/\delta)=O(\sqrt N)$.
\end{itemize}

\section{The distinguisher and the pair encoding}\label{sec:existence}

\subsection{Decoding the block parities}

Fix integers $n,m\ge1$ with $nm\le N$. The first $nm$ input positions form $n$ consecutive blocks of length $m$. The remaining positions are padding. For $x\in\{0,1\}^N$, let $y_i(x)$ be the XOR of the bits in block $i$. Define the \emph{decoded word} $z(x)\in\{0,1\}^n$ by
\[
 z_i(x)=\bigoplus_{j=i}^n y_j(x),\qquad 1\le i\le n.
\]
With $z_{n+1}(x)=0$, the inverse relation is $y_i(x)=z_i(x)\oplus z_{i+1}(x)$. Thus $y\mapsto z$ is a binary linear bijection. Since each $y_i(x)$ is a parity of input bits, the decoder $x\mapsto z(x)$ is binary linear as well.

\paragraph{The reflection program.}
Fix $c\in\F_3^n$. To evaluate $c\cdot z(x)$ while reading the blocks from left to right, we use later reflections to put the suffix parity signs on earlier contributions. Cumulative offsets then give the desired coefficients $c_i$ after telescoping.

Put $a_0=0$ and $a_i=\sum_{j=1}^i c_j$ in $\F_3$. The \emph{reflection program for $c$} has state set $\F_3$, starts at $0$, and accepts exactly when it ends at $0$. It reads the bits in order. In block $i$, a zero bit applies the identity and a one bit applies $v\mapsto -v+a_i$. At padding positions both bits apply the identity. Each transition is a permutation, so this is an ordered width-three read-once permutation branching program.

For example, take $c=(1,1,1)$ and the three input blocks $01$, $10$, $01$. Each block applies its reflection once, so the states at the block boundaries are $0\to1\to1\to2$. The block parities are $111$, whose suffix parities give the decoded word $101$. The final state $2$ is the Hamming weight of that word modulo three.

The reflection in block $i$ squares to the identity. Writing $v_i$ for the state after that block and suppressing the argument $x$ in $y$ and $z$, we therefore have $v_i=(-1)^{y_i}v_{i-1}+a_i y_i$, with $v_0=0$. Iterating the recurrence in $\F_3$ gives
\[
 v_n
 =\sum_{i=1}^n a_i y_i(-1)^{z_{i+1}}
 =\sum_{i=1}^n a_i(z_i-z_{i+1})
 =\sum_{i=1}^n c_i z_i.
\]
In the first equality the sign of the contribution from block $i$ is $\prod_{j>i}(-1)^{y_j}=(-1)^{z_{i+1}}$. In the second we use the integer identity $(u\oplus v)(-1)^v=u-v$ for bits $u,v$. The final equality follows by collecting the coefficient $a_i-a_{i-1}=c_i$ of each $z_i$, using $z_{n+1}=0$. The padding leaves this state unchanged.

Write $B_{n,m}$ for the choice $c=(1,\ldots,1)$. In this case $a_i=i\bmod 3$ and the program accepts exactly when $\wt(z(x))\equiv0\pmod3$. On uniform input the block parities are independent fair bits because the blocks are nonempty and disjoint. The decoded word is then uniform by the bijection above. In particular the reflection program for $c$ accepts uniform input with probability $\Pr[c\cdot\U_n=0]$.

\paragraph{Uniform acceptance of $B_{n,m}$.}
Let $W=\wt(\U_n)$ and $p_n=\Pr[W\equiv0\pmod3]$. The identity $\mathbf1_{\{w\equiv0\bmod3\}}=(1+\omega^w+\omega^{2w})/3$ holds for every integer $w$. Independence gives $\E\,\omega^W=((1+\omega)/2)^n$, and $\E\,\omega^{2W}$ is its complex conjugate. As $(1+\omega)/2=e^{\pi i/3}/2$, it follows that
\begin{equation}\label{eq:pn}
 \Pr[B_{n,m}(\U_N)=1]=p_n
 =\frac{1+2^{1-n}\cos(n\pi/3)}{3},
 \qquad
 \left|p_n-\frac13\right|\le \frac{2^{1-n}}{3}.
\end{equation}

\subsection{Encoding words by pairs}\label{sec:pairs}

Let $Z\in\{0,1\}^n$ be a $\xi$-biased random word. Set $Z_{n+1}=0$ and $Y_i=Z_i\oplus Z_{i+1}$. The encoded word $X\in\{0,1\}^{2n}$ consists of the pairs
\[
 (X_{2i-1},X_{2i})=(R_i,R_i\oplus Y_i),\qquad 1\le i\le n,
\]
where $R=(R_1,\ldots,R_n)$ is uniform and independent of $Z$. The pair parities give $Y$, so decoding with $m=2$ recovers $Z$. The first bit of each pair recovers $R_i$. Thus the encoding is a bijection $\{0,1\}^n\times\{0,1\}^n\to\{0,1\}^{2n}$. In particular, uniform $Z$ and $R$ produce uniform $X$.

\paragraph{Product tests.}
For every product $\Psi$ of complex \emph{unary functions} (functions of one bit), each of modulus at most one, the encoded word satisfies
\begin{equation}\label{eq:pair-claim}
 \left|\E\,\Psi(X)-\E\,\Psi(\U_{2n})\right|\le\xi .
\end{equation}
To see this, write the two factors on pair $i$ as $f(b)=f_0+f_1(-1)^b$ and $g(b)=g_0+g_1(-1)^b$. Averaging over the fair share with the parity fixed at $y\in\{0,1\}$ gives
\[
 \E_{R_i}\big[f(R_i)g(R_i\oplus y)\big]=f_0g_0+f_1g_1(-1)^y .
\]
The two coefficients on the right have total absolute value at most one, since
\[
 |f_0g_0|+|f_1g_1|
 \le \sqrt{(|f_0|^2+|f_1|^2)(|g_0|^2+|g_1|^2)}\le1.
\]
Here Cauchy--Schwarz gives the first inequality, and one-bit Parseval gives the second because $|f|,|g|\le1$.

For a fixed vector of parities $y$, let $H(y)$ be the average of $\Psi$ over all shares. Independence makes $H(y)$ the product of the $n$ one-pair averages. Each average depends on just one $y_i$, so multiplying their Fourier expansions gives $\sum_{a\in\F_2^n}|\widehat H(a)|\le1$, where $\widehat H(a)=\E[H(\U_n)(-1)^{a\cdot\U_n}]$. The invertible binary linear map $Z\mapsto Y$ pulls each nonconstant character of $Y$ back to a nonconstant character of $Z$. Hence $Y$ is $\xi$-biased. Subtracting the expectation of $H$ on a uniform parity vector cancels the constant term and gives
\[
 \left|\E\,H(Y)-\E\,H(\U_n)\right|
 \le \xi \sum_{a\ne0}|\widehat H(a)|\le\xi.
\]
The expectations on the left are the two in \eqref{eq:pair-claim}.

\paragraph{Linear tests.}
Binary characters are products of one-bit functions, so \eqref{eq:pair-claim} gives $\xi$-bias for $X$. For each $c\in\F_3^{2n}$ and $u\in\F_3$, apply the residue filter above to $c\cdot X-u$ and to $c\cdot\U_{2n}-u$. The constant terms cancel. The two remaining terms use the phases $\omega^{jc\cdot x}$, $j=1,2$, which are products of one-bit functions. Each phase discrepancy is at most $\xi$, so the absolute difference between the two residue probabilities is at most $2\xi/3$. This proves \eqref{eq:pbg} with error $2\xi/3$.

\begin{proposition}[Reduction to decoded words]\label{prop:decoded-words}
Let $Z\in\{0,1\}^n$ be $\xi$-biased and suppose all pairwise Hamming distances in its support are divisible by three. Let $X$ be the pair encoding of $Z$ with independent fair shares. Then $X$ is $\xi$-biased and fools linear sums modulo three with error $2\xi/3$. The program $B_{n,2}$ accepts the XOR of every pair of words in the support of $X$ and accepts uniform input with probability $p_n$ from \eqref{eq:pn}.
\end{proposition}

\begin{proof}
The two modular guarantees follow from \eqref{eq:pair-claim} and the residue calculation above. For any two encoded words $x,x'$, the decoder gives $z(x\oplus x')=z(x)\oplus z(x')$ by binary linearity. Its Hamming weight is divisible by three by the support condition, so $B_{n,2}$ accepts. Equation~\eqref{eq:pn} gives the uniform acceptance probability. Trailing bits with identity transitions leave both the decoded word and the program's decision unchanged.
\end{proof}

\section{The explicit generator}\label{sec:iid}

The generator assembles its $N$ output bits in the order below. The parameter $r_0$ is the number of seed bits used for the active pairs and padding together.

\begin{center}
\begin{tabularx}{\linewidth}{@{}l c >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Output part} & \textbf{Bits} & \textbf{Role} \\
\midrule
Active pairs & $2n$ & Encode the decoded word and determine the program's decision. \\
Padding & $N-2n-4r_0$ & Fill the required length while preserving the modular guarantees. \\
Encoded tag & $4r_0$ & Allow recovery of the full seed from the output. \\
\bottomrule
\end{tabularx}
\end{center}

The program uses identity transitions on the padding and the tag. The following lemma supplies the decoded words required by Proposition~\ref{prop:decoded-words} and gives a way to find them. Section~\ref{sec:isotropic} proves the lemma.

\begin{lemma}[Binary section of a ternary subspace]\label{lem:isotropic}
For every positive integer $n$ divisible by four there is a family $\mathcal C_n$ of subsets of $\{0,1\}^n$ with the following properties.
\begin{enumerate}
\item[(i)] Every $D\in\mathcal C_n$ contains $0$ and satisfies $3\mid\wt(z\oplus z')$ for all $z,z'\in D$.
\item[(ii)] There are absolute constants $\kappa>0$ and $n_0$ such that, for every $n\ge n_0$ divisible by four, some $D\in\mathcal C_n$ is $2^{-\kappa n}$-biased.
\item[(iii)] A deterministic algorithm enumerates descriptions of the members and computes, for each member $D$, its size and all parity sums $\sum_{z\in D}(-1)^{a\cdot z}$ exactly, in total time $2^{O(n)}$ and workspace $O(n)$. A description occupies $O(n)$ bits and allows membership in $D$ to be tested within the same time and space bounds.
\end{enumerate}
\end{lemma}

\subsection{Sampling the decoded word}\label{sec:decoded-sampler}

\paragraph{Indexing with a binary seed.}
To sample from an ordered set of size $J\ge1$, interpret $L$ fair bits as an integer in $\{0,\ldots,2^L-1\}$ and use its remainder modulo $J$ as a zero-based index. Each index has either $\lfloor2^L/J\rfloor$ or $\lceil2^L/J\rceil$ preimages. Its probability therefore differs from $1/J$ by at most $2^{-L}$, so the total variation distance from uniform is at most $J/2^L$. Changing a law by total variation at most $\tau$ changes the expectation of a function of modulus at most one by at most $2\tau$.

\paragraph{Choosing and sampling $D$.}
Set $b=\lceil\log_2(1/\delta)\rceil+6$ and $\eta=2^{-b}\le\delta/64$. Examine the multiples $n$ of four with $n\ge\max(64,\lceil\log N\rceil)$ in increasing order. For each $n$, search the family $\mathcal C_n$ in its enumeration order for the first $D$ satisfying
\[
 2^b\left|\sum_{z\in D}(-1)^{a\cdot z}\right|\le |D|
 \qquad\text{for every nonzero }a\in\F_2^n .
\]
This is an exact integer test for $\eta$-bias. Some candidate qualifies once $n\ge n_0$ and $\kappa n\ge b$, by Lemma~\ref{lem:isotropic}(ii). This bounds the stopping length by $O(b+\log N)$. The algorithm uses the integer test to decide when to stop.

Order $D$ lexicographically and index it using $n+b$ fair bits. The sampled word $Z$ lies in $D$ and its law has total variation distance at most $|D|/2^{n+b}\le\eta$ from uniform on $D$. Thus its bias is at most $\eta+2\eta=3\eta$. Encode $Z$ using the $n$ additional fair shares of Section~\ref{sec:pairs}. These $2n$ active bits satisfy \eqref{eq:pair-claim} with $\xi=3\eta$. By Lemma~\ref{lem:isotropic}(i), $B_{n,2}$ accepts whenever the first $2n$ bits are the XOR of two active outputs. Since $n\ge\lceil\log N\rceil$, \eqref{eq:pn} gives $|p_n-1/3|\le 2/(3N)$.

\subsection{Padding with a short seed}\label{sec:fields}

\paragraph{Small-bias vectors.}
For $p\in\{2,3\}$, write $e_p(u)=\exp(2\pi i u/p)$ using an integer representative of $u\in\F_p$. A random vector $V\in\F_p^T$ is \emph{$\varepsilon$-biased} if $|\E e_p(c\cdot V)|\le\varepsilon$ for every nonzero $c\in\F_p^T$. For $p=2$ this is the binary definition.

Given $T\ge1$ and $0<\varepsilon\le1$, let $Q=p^k$ be the smallest power of $p$ with $Q\ge2T/\varepsilon$. First take $a,t$ independent and uniform in $\F_Q$ and set $V_j=\Tr(ta^{j-1})$ for $1\le j\le T$, where $\Tr=\Tr_{\F_Q/\F_p}$. For $c\ne0$, put $h_c(X)=\sum_{j=1}^T c_jX^{j-1}$. This polynomial is nonzero and has degree at most $T-1$, and $c\cdot V=\Tr(t h_c(a))$.

The trace $\Tr(x)=\sum_{i=0}^{k-1}x^{p^i}$ is $\F_p$-linear and takes values in $\F_p$ because $\Tr(x)^p=\Tr(x)$. Its defining polynomial is nonzero and has degree less than $Q$, so the trace is onto $\F_p$. If $h_c(a)\ne0$, the trace of $t h_c(a)$ is therefore uniform on $\F_p$ and the phase averages to zero over $t$. If $h_c(a)=0$, the phase is one. The character expectation is $\Pr[h_c(a)=0]\le (T-1)/Q\le\varepsilon/2$. For $p=2$ this is the powering construction of~\cite[Section~5]{aghp}, expressed using the trace pairing.

For $p=2$, the pair $(a,t)$ uses exactly $2k$ fair bits. For $p=3$, order the $Q^2$ pairs lexicographically by their polynomial-basis coefficients and index this list with $\lceil\log_2(4Q^2/\varepsilon)\rceil$ fair bits. This changes the law by at most $\varepsilon/4$ in total variation and changes any phase expectation by at most $\varepsilon/2$. In either case the output is $\varepsilon$-biased and the seed length is $O(\log(T/\varepsilon))$.

\paragraph{Field arithmetic.}
Use the polynomial basis modulo the first monic irreducible polynomial of degree $k$ over $\F_p$ in lexicographic order. Enumerate monic candidates and test divisibility by monic polynomials of degrees $1$ through $\lfloor k/2\rfloor$. A reducible candidate has a factor in this range. Storing a candidate, a trial divisor, and a polynomial remainder uses $O(k)$ bits for fixed $p$, and the search takes $p^{O(k)}$ time. In this basis, computing $a^{j-1}$ by repeated squaring and evaluating the trace use $O(k+\log T)$ workspace. Thus a coordinate is computable in time polynomial in $T$ and $1/\varepsilon$ and workspace $O(\log(T/\varepsilon))$. The precisions used below are dyadic, so all seed lengths can be computed using integer comparisons.

\paragraph{The padding source.}
The padding combines a binary mask, which controls binary characters and ternary tests with few nonzero coefficients, with a source whose dense ternary phases have small means. Use disjoint seed bits for two $\beta$-biased vectors $U_1,U_2\in\F_3^N$, with $\beta=\eta^4$, and a binary $\eta^3$-biased vector $\Gamma\in\{0,1\}^N$. Form the binary word $(U_1+U_2)^2\oplus\Gamma$, where the sum and the coordinatewise square are over $\F_3$. Every square is a bit. We use as many initial coordinates as needed. Conditional on $U_1,U_2$, the XOR by their squared sum changes any binary character of $\Gamma$ only by a sign. Thus every nonconstant binary character of the padding has expectation of modulus at most $\eta^3$.

Consider a ternary phase $\omega^{c\cdot x}$ of the padding, with nonzero coefficients on $I$. We may extend $c$ by zeros to length $N$.

\emph{Fewer than $4b$ nonzero coefficients.}
Fix $U_1,U_2$. The phase is a function of modulus one on the $|I|$ mask bits $\Gamma_I$. Parseval and Cauchy--Schwarz bound its binary Fourier coefficient mass by $2^{|I|/2}$. The bias bound on $\Gamma$ therefore shows that replacing $\Gamma_I$ by fair bits changes its expectation by at most $\eta^3 2^{|I|/2}\le\eta$. With the fair mask, the tested output bits are fair.

\emph{At least $4b$ nonzero coefficients.}
Fix $\Gamma$. Complementing a bit reverses its coefficient in the exponent and adds a constant. Up to a factor of modulus one, the phase is $\omega^{P(U_1+U_2)}$ with $P(w)=\sum_{j\in I}c'_j w_j^2$ and $c'_j\ne0$ for all $j\in I$. Let $U'_1$ be an independent copy of $U_1$. By Cauchy--Schwarz and expansion of the squared modulus,
\[
\begin{aligned}
 \big|\E\,\omega^{P(U_1+U_2)}\big|^2
 &\le \E_{U_2}\big|\E_{U_1}\omega^{P(U_1+U_2)}\big|^2\\
 &= \E_{U_1,U'_1}\E_{U_2}\omega^{P(U_1+U_2)-P(U'_1+U_2)}\\
 &\le \beta+\Pr[(U_1)_I=(U'_1)_I].
\end{aligned}
\]
Indeed, the exponent in the second line is affine in $U_2$, with coefficient $2c'_j(U_{1,j}-U'_{1,j})$ for $j\in I$. Unless the two restrictions to $I$ coincide, this is a nonzero frequency. Taking absolute values of the inner averages then gives the last inequality. Ternary character orthogonality and independence give
\[
 \Pr[(U_1)_I=(U'_1)_I]
 = 3^{-|I|}\sum_{y\in\F_3^I}\big|\E\,\omega^{y\cdot (U_1)_I}\big|^2
 \le 3^{-|I|}+\beta^2 .
\]
Since $|I|\ge4b$, we have $3^{-|I|}\le2^{-|I|}\le\eta^4$. Thus the generated phase mean has modulus at most $(2\eta^4+\eta^8)^{1/2}\le\sqrt3\,\eta^2$, uniformly in the fixed mask. The mean on fair input has modulus $2^{-|I|}$, as each nonzero coefficient contributes a factor of modulus $1/2$. The phase discrepancy is therefore at most $\sqrt3\,\eta^2+\eta^4\le3\eta$.

In both cases the padding has discrepancy at most $3\eta$ for every ternary phase. The same bound holds for binary characters by the mask estimate. The active pairs and the padding are independent, so the expectation of each test on their concatenation factors. Using the triangle inequality for products of two means of modulus at most one, the concatenation has discrepancy at most $3\eta+3\eta=6\eta$ for every binary character and ternary phase.

\subsection{Injectivity and resource bounds}

The core, consisting of the active pairs and padding, already fools the two families of tests. To make the output determine the seed, we append a tag that depends on the core seed $s$. A test on the concatenation includes a factor depending on $s$, so we need the following bound on tag characters against any bounded multiplier of $s$.

\begin{lemma}[Injective tag]\label{lem:tag}
Let $a\ge1$ be an integer. Identify $\{0,1\}^a$ with $\F_{2^a}$ by an $\F_2$-linear bijection, and let $s,t$ be independent and uniform in $\F_{2^a}$. Define $W(s,t)\in\F_{2^a}^2\cong\{0,1\}^{2a}$ by
\[
 W(s,t)=(t,st) \quad\text{if } t\ne0,\qquad W(s,t)=(0,s)\quad\text{if } t=0.
\]
Then $(s,t)\mapsto W(s,t)$ is injective. For every nonzero $v\in\F_2^{2a}$ and every $f:\F_{2^a}\to\mathbb C$ of modulus at most one,
\[
 \big|\E[f(s)(-1)^{v\cdot W(s,t)}]\big|\le3\cdot2^{-a}.
\]
\end{lemma}

\begin{proof}
The first component recovers $t$. If $t\ne0$, divide the second component by $t$ to recover $s$. If $t=0$, the second component is $s$.

Put $Q=2^a$ and let $\chi(x)=(-1)^{\Tr_{\F_Q/\F_2}(x)}$. Because the trace is a nonzero linear map and multiplication by any nonzero scalar is bijective, the pairing $(u,x)\mapsto\Tr(ux)$ is nondegenerate. Thus a nonconstant binary character of $\F_Q^2$ has the form $(x,y)\mapsto\chi(\mu x+\nu y)$ for $(\mu,\nu)\ne(0,0)$. If $\nu=0$, its conditional mean given $s$ is $\E_t\chi(\mu t)=0$. If $\nu\ne0$, the conditional mean for the uncorrected pair $(t,st)$ is $\E_t\chi(t(\mu+\nu s))=\mathbf1_{\{s=\mu/\nu\}}$, since the field has characteristic two. The corrected tag differs at $t=0$ only, so this conditional mean changes by at most $2/Q$. Since $|f|\le1$, multiplying by $f(s)$ and averaging over $s$ bounds the absolute expectation by $1/Q+2/Q$.
\end{proof}

\paragraph{The generator.}
Let $s$ be the joint seed for the active pairs and the three padding vectors. Its length $r_0$ is the sum of $2n+b$ for the active pairs and the three padding seed lengths. The latter are planned for length $N$, so $r_0$ is fixed before the padding is truncated. From the bounds above, $b\le r_0=O(b+\log N)$ and $2n+4r_0\le C_1(b+\log N)$ for an absolute constant $C_1$. If $\delta\ge2^{-cN}$, then $b\le cN+7$. Choose $0<c\le1/(2C_1)$. For all sufficiently large $N$ this gives $2n+4r_0\le N$, since $C_1(\log N+7)\le N/2$.

The core has $N-4r_0$ bits, with the $2n$ active bits followed by the required prefix of the padding. Choose $t$ independently and uniformly on $r_0$ bits and use Lemma~\ref{lem:tag} with $a=r_0$. As in Section~\ref{sec:pairs}, we encode a prescribed parity using two bits. For each of the $2r_0$ bits $W_j$, append $(H_j,H_j\oplus W_j)$, where $H$ consists of $2r_0$ independent fair bits and is independent of $(s,t)$. Averaging over these shares converts ternary phases on the pairs into combinations of binary characters of $W$, to which the lemma applies. The seed $(s,t,H)$ has $4r_0$ bits. From the final pairs one recovers $H$ and $W$, and $W$ recovers $(s,t)$. This proves injectivity, so the output on a uniform seed is uniform on the image.

\paragraph{Error.}
For a binary character or ternary phase $\Psi$ on the output, write $\Psi=\Psi_{\rm c}\Psi_{\rm t}$ for its factors on the core and the appended pairs. Write $f(s)$ for $\Psi_{\rm c}$ evaluated on the core. Averaging $\Psi_{\rm t}$ over $H$ with $W$ fixed gives $\sum_v\phi_v(-1)^{v\cdot W}$ with $\sum_v|\phi_v|\le1$, by the one-pair calculation of Section~\ref{sec:pairs}. Averaging this expansion over uniform $W$ shows that $\phi_0=\E\,\Psi_{\rm t}(\U_{4r_0})$, since independent uniform $W,H$ generate uniform pairs. Hence
\[
\begin{aligned}
 \E\,\Psi(G(s,t,H))
   &=\phi_0\,\E f(s)+\sum_{v\ne0}\phi_v\,\E[f(s)(-1)^{v\cdot W(s,t)}],\\
 \E\,\Psi(\U_N)&=\phi_0\,\E\,\Psi_{\rm c}(\U_{N-4r_0}).
\end{aligned}
\]
The core discrepancy is at most $6\eta$. Lemma~\ref{lem:tag} bounds each weighted character expectation by $3\cdot2^{-r_0}\le3\eta$, even though $f(s)$ depends on the same seed used in the tag. Thus the overall discrepancy is at most
\[
 |\phi_0|\,6\eta+\sum_{v\ne0}|\phi_v|\,3\eta\le6\eta<\delta .
\]
For binary characters this proves $\delta$-bias. For a ternary residue test, Fourier inversion as in Section~\ref{sec:pairs} combines the two nonconstant phases to give error at most $(6\eta+6\eta)/3=4\eta<\delta$ in \eqref{eq:pbg}.

\paragraph{Evaluation resources.}
The seed length is $4r_0=O(\log(N/\delta))$. Given $N$ and $\lceil\log_2(1/\delta)\rceil$, the algorithm first determines $D$, $n$, and the seed lengths. To compute an active bit, it can unrank $Z$ by scanning the binary words in lexicographic order, counting only members of the selected $D$ until the sampled index is reached. It then uses the relevant share and the consecutive difference of $Z$. The search and unranking take time $2^{O(n)}\operatorname{poly}(b+\log N)$ and workspace $O(n+b+\log N)$ by Lemma~\ref{lem:isotropic}(iii). A padding bit needs one coordinate of each of the three padding vectors. A bit in the appended pairs uses the corresponding share and, if needed, a coordinate of the tag. These operations use the field arithmetic above, with field degrees $O(b+\log N)$. Thus each output bit is computable in time polynomial in $N$ and $1/\delta$ and workspace $O(\log(N/\delta))$. Together with the acceptance calculation for $B_{n,2}$, this proves Theorem~\ref{thm:iid} given Lemma~\ref{lem:isotropic}.

\paragraph{Dependence on the constants.}
The estimates of Section~\ref{sec:isotropic} give effective values of $\kappa$ and $n_0$, and hence an effective choice of $c$. The stopping guarantee comes from reaching an admissible $n$ with $\kappa n\ge b$, so the proved polynomial running-time bound can have a large exponent in $1/\delta$.

\section{Constructing the set of decoded words}\label{sec:isotropic}

Orthogonality gives the distance property in Lemma~\ref{lem:isotropic}. To bound the bias, we scale each Walsh sum by the approximate size of the binary section and control the sum of the $32$nd powers of the resulting quantities. In expectation, the empty mask contributes $1+O(\gamma^n)$ for some absolute $\gamma<1$, and the upper bound on the entire sum is also $1+O(\gamma^n)$. Subtracting the empty-mask contribution leaves an exponentially small bound for all the nonempty masks together. This is why the contribution from full-rank tuples must be estimated accurately. We first work with a uniformly random maximal totally isotropic subspace and then transfer the moment estimates to a family that can be searched in $2^{O(n)}$ time.

\begin{proof}[Proof of Lemma~\ref{lem:isotropic}]
Write $n=2d$, with $d$ even. We use the standard dot product on $\F_3^n$. A subspace $H$ is \emph{totally isotropic} if $x\cdot y=0$ for all $x,y\in H$, and it is maximal if it is maximal by inclusion among such subspaces. Put $D(H)=H\cap\{0,1\}^n$, viewing the bits as elements of $\F_3$. This set contains zero. For $x,y\in D(H)$, we have
\[
 \wt(x\oplus y)\equiv x\cdot x+y\cdot y-2x\cdot y=0\pmod3.
\]
The congruence is the sum of the bit identities $x_i\oplus y_i=x_i+y_i-2x_i y_i$. This proves the distance property for every candidate we will construct.

\paragraph{Split coordinates and subspace counts.}
On each group of four coordinates use
\[
 e_1=(1,1,1,0),\quad e_2=(1,-1,0,1),\quad
 f_1=(1,1,-1,0),\quad f_2=(1,-1,0,-1).
\]
Over $\F_3$, their Gram matrix in this order has zero diagonal blocks and identity off-diagonal blocks. It is invertible, so these vectors are a basis. Collecting them over the $d/2$ groups gives coordinates $(u,v)\in\F_3^d\times\F_3^d$ in which the pairing is
\[
 \langle(u,v),(u',v')\rangle=u\cdot v'+v\cdot u'.
\]
We call this the split form of dimension $2d$. In particular a vector is isotropic, meaning that its self-pairing is zero, exactly when $u\cdot v=0$.

For any isotropic line $\Lambda$, the quotient $\Lambda^\perp/\Lambda$ has the split form of dimension $2(d-1)$. We give a coordinate proof. For background on split orthogonal geometry, see~\cite[Chapter~III]{artin}. Choose a nonzero $(u,v)$ on the line and swap the two halves if necessary to make $u\ne0$. For an invertible matrix $A$, the map $(u,v)\mapsto(Au,(A^{-1})^\top v)$ preserves the pairing. Choose $A$ so that the first half becomes the first coordinate vector $\mathbf e$. The transformed second half $v'$ has first coordinate zero by isotropy. There is an alternating matrix $T_*$ with $T_*\mathbf e=v'$, obtained by specifying its first column, its negative transpose in the first row, and zero elsewhere. The map $(u,v)\mapsto(u,v-T_*u)$ preserves the pairing because $T_*^\top=-T_*$. It takes $(\mathbf e,v')$ to $(\mathbf e,0)$. For the line generated by $(\mathbf e,0)$, orthogonality imposes $v_1=0$, and quotienting by the line removes $u_1$. The remaining pairing is the claimed split form.

The pairing descends to $\Lambda^\perp/\Lambda$ for any totally isotropic $\Lambda$. Taking images and inverse images gives an inclusion-preserving correspondence between its totally isotropic subspaces and those of the ambient space that contain $\Lambda$. In particular it preserves maximality. Quotienting by a line in $\Lambda$ and then by the image of $\Lambda$ gives the same quotient as $\Lambda^\perp/\Lambda$. Iterating the line case shows that the quotient for a $j$-dimensional $\Lambda$ is split of dimension $2(d-j)$. Taking a line in a maximal totally isotropic subspace and inducting on $d$ shows that every maximal totally isotropic subspace has dimension $d$.

Let $\Phi(d)$ be the number of maximal totally isotropic subspaces in the split form of dimension $2d$. There are $3^d-1$ nonzero isotropic vectors with $u=0$. Each of the $3^d-1$ nonzero choices of $u$ has $3^{d-1}$ choices of $v$ in $u^\perp$. Thus there are $(3^d-1)(3^{d-1}+1)$ nonzero isotropic vectors. Each line has two nonzero vectors, and each maximal totally isotropic subspace has $(3^d-1)/2$ lines. Each isotropic line belongs to $\Phi(d-1)$ maximal subspaces by the quotient correspondence. Double counting the incident pairs gives $\Phi(d)=(3^{d-1}+1)\Phi(d-1)$, with $\Phi(0)=1$. Thus for a uniform maximal totally isotropic $H$, the probability that it contains a prescribed totally isotropic $j$-dimensional subspace is
\[
 \pi_j=\frac{\Phi(d-j)}{\Phi(d)}
      =\prod_{s=d-j}^{d-1}(3^s+1)^{-1}
      \le 3^{-dj+j(j+1)/2}\qquad(0\le j\le d).
\]
The empty product gives $\pi_0=1$.

For the rest of the moment calculation write $D=D(H)$ and $K=2^n3^{-d}$. A binary word $x$ is isotropic exactly when its weight is divisible by three. There are $2^n p_n$ such words by \eqref{eq:pn}, including zero, which belongs to every $H$. Hence
\[
 \E|D|=1+(2^n p_n-1)\pi_1,\qquad
 \frac{\E|D|}{K}=1+O(\gamma^n)
\]
for an absolute $\gamma<1$. For the second identity use $p_n=1/3+O(2^{-n})$, $3^d\pi_1=3/(1+3^{1-d})$, and $K^{-1}=(\sqrt3/2)^n$. Below, $\gamma$ may be increased while staying strictly below one.

\paragraph{The Walsh moment and the Gram matrix.}
Fix $\ell=32$ and assume $d\ge\ell$ for the moment estimates. For $S\subseteq[n]$ let $A_S=\sum_{x\in D}(-1)^{\sum_{i\in S}x_i}$. Expanding the powers and summing over $S$ gives
\[
 \sum_{S\subseteq[n]}A_S^\ell
 =2^n\#\{(x_1,\ldots,x_\ell)\in D^\ell:x_1\oplus\cdots\oplus x_\ell=0\},
\]
by Walsh orthogonality. Write an $\ell$-tuple as an $\ell\times n$ matrix $X$ with these words as rows. Its XOR is zero exactly when every column is in the set $E_\ell$ of even-weight binary vectors in $\F_3^\ell$, which has size $2^{\ell-1}$. Over $\F_3$, the row span is totally isotropic exactly when $XX^\top=0$. Thus for a prescribed such matrix of rank $j$, the probability all its rows belong to $H$ is $\pi_j$ if $XX^\top=0$, and zero otherwise.

Let $V,V_1,\ldots,V_n$ be independent and uniform on $E_\ell$. When the columns of $X$ are the $V_i$, its Gram matrix is $\sum_i V_iV_i^\top$. Let $\mathcal S_\ell$ be the space of symmetric $\ell\times\ell$ matrices over $\F_3$, with dual $\mathcal S_\ell^*$, and put $m_\ell=\ell(\ell+1)/2$. Additive character orthogonality gives
\[
 \Pr\!\left[\sum_i V_iV_i^\top=0\right]
 =3^{-m_\ell}\sum_{\lambda\in\mathcal S_\ell^*}
       \left(\E\,\omega^{\lambda(VV^\top)}\right)^n .
\]
For $\lambda\ne0$, the phase in this expectation is nonconstant on $E_\ell$. Indeed, evaluating the linear functional $\lambda$ at $vv^\top$ for binary $v$ gives $Q(v)=\sum_i a_i v_i+\sum_{i<j}b_{ij}v_iv_j$, with the coefficients specifying $\lambda$ in the coordinates on and above the diagonal. If the phase is constant, it is one at $v=0$, so $Q$ vanishes on $E_\ell$. Weight-two inputs give $b_{ij}=-a_i-a_j$. Substituting into $Q$ on each weight-four input gives $-2\sum_{i\in J}a_i=0$ for every four-set $J$. For any pair of indices one can compare two such sets with three common indices, since $\ell\ge5$. This makes all $a_i$ equal, and then $4a_i=0$ in $\F_3$ gives $a_i=0$ for every $i$. Thus all $b_{ij}=0$ as well, forcing $\lambda=0$.

For a nonconstant phase, at least two distinct cube roots each occur with probability at least $1/|E_\ell|$. If their three probabilities are $q_0,q_1,q_2$, the squared modulus of the mean is $1-3\sum_{i<j}q_iq_j\le1-3/|E_\ell|^2$. Therefore only the trivial character contributes the main term, and
\[
 \Pr\!\left[\sum_i V_iV_i^\top=0\right]=3^{-m_\ell}+O(\gamma^n).
\]

\paragraph{Columns in a proper subspace.}
For a subspace $W\subseteq\F_3^\ell$ of codimension $h\ge1$, write $u_W=|E_\ell\cap W|/|E_\ell|$ and $\rho=\sqrt3/2$. Some $\ell-h$ coordinate positions determine every vector of $W$, by selecting independent columns in a basis matrix. Thus $W$ contains at most $2^{\ell-h}$ binary vectors, which gives $u_W\le2^{1-h}$. For $U$ uniform on the full binary cube of length $\ell$,
\[
 u_W=\E\,\mathbf1_{\{U\in W\}}\big(1+(-1)^{\wt(U)}\big).
\]
The unsigned term is at most $2^{-h}$. For the signed term, expand $\mathbf1_{\{U\in W\}}$ as $3^{-h}\sum_{y\in W^\perp}\omega^{y\cdot U}$. Independence of the coordinates of $U$ gives the signed character mean
\[
 \E\big[(-1)^{\wt(U)}\omega^{y\cdot U}\big]
 =\prod_{i=1}^\ell\frac{1-\omega^{y_i}}2 .
\]
Each factor has modulus at most $\rho$, so the signed term has modulus at most $\rho^\ell$. Hence
\[
 u_W\le\min\{2^{1-h},\,2^{-h}+\rho^\ell\}<3^{-h/2}.
\]
For $1\le h\le4$ the strict inequality follows from $\rho^{32}=(3/4)^{16}<1/64$ and $2^{-h}+1/64<3^{-h/2}$ for these four values. For $h\ge5$, it follows from $2\rho^h\le2\rho^5<1$. These estimates are the reason for fixing $\ell=32$.

\paragraph{Bounds for the uniform subspace.}
Normalize the expected Walsh moment by $K^\ell$. Since $2^n|E_\ell|^n/K^\ell=3^{d\ell}$, the contribution from rank $\ell$ is bounded above by counting all zero-Gram matrices with columns in $E_\ell$. The factor $3^{-m_\ell}$ from the Gram constraint cancels the factor $3^{m_\ell}$ in the upper bound on $3^{d\ell}\pi_\ell$. Thus the contribution is at most
\[
 3^{d\ell}\pi_\ell\big(3^{-m_\ell}+O(\gamma^n)\big)
 \le 1+O(\gamma^n).
\]
For exact rank $j=\ell-h<\ell$ and a prescribed column space $W$ of dimension $j$, bound the count by all column sequences in $E_\ell\cap W$. The normalized contribution is at most
\[
 3^{d\ell}\pi_j u_W^n
 \le 3^{j(j+1)/2}(3^{h/2}u_W)^n ,
\]
where $d=n/2$. This includes $j=0$. The number of subspaces $W$ depends only on $\ell$, and the preceding strict bound gives exponential decay uniformly over them. Thus $\E\sum_S(A_S/K)^\ell\le 1+O(\gamma^n)$.

Write $\zeta=|D|/K=A_\varnothing/K$. Since $\ell$ is even, all terms in the Walsh moment are nonnegative. By Jensen, $\E\zeta^\ell\ge(\E\zeta)^\ell\ge1-O(\gamma^n)$, so subtracting the empty-mask term bounds the sum over nonempty masks. Also $\E\zeta^2\le(\E\zeta^\ell)^{2/\ell}\le1+O(\gamma^n)$. Combining this with the first moment estimate gives the two bounds we will transfer,
\[
 \E\sum_{S\ne\varnothing}(A_S/K)^\ell=O(\gamma^n),
 \qquad
 \E(\zeta-1)^2=O(\gamma^n).
\]

\paragraph{Passing to alternating graphs.}
In the split coordinates, for a matrix $T$ over $\F_3$ let $H_T=\{(u,Tu):u\in\F_3^d\}$. It has dimension $d$, and the pairing of $(u,Tu)$ and $(u',Tu')$ is $u\cdot (T+T^\top)u'$. Thus the graphs of alternating $T$ are maximal totally isotropic, with a distinct graph for each $T$. There are $3^{d(d-1)/2}$ such matrices, since their strictly upper-triangular entries are free and their diagonals are zero. Their graphs form a fraction
\[
 \frac{3^{d(d-1)/2}}{\Phi(d)}
 =\frac1{2\prod_{s=1}^{d-1}(1+3^{-s})}
 \ge \tfrac12 e^{-1/2}
\]
of all maximal totally isotropic subspaces, using $\sum_{s\ge1}3^{-s}=1/2$. The two quantities whose expectations we bounded are nonnegative. Conditioning on this graph event multiplies either bound by at most $2e^{1/2}$. The resulting distribution is that of $H_T$ for a uniform alternating $T$.

\paragraph{A family with the same moments.}
The graph family still has $3^{d(d-1)/2}$ members. For the two moment estimates we only need to match the probability that any list of at most $\ell$ prescribed words belongs to the graph. The following family matches these probabilities with a description of $O(n)$ bits.

Identify $\F_3^d$ with $\F_{3^d}$ using the polynomial basis of Section~\ref{sec:fields}. Transposes are taken in the coordinate dot product on $\F_3^d$. Put $h_0=\min(2\ell,d)$ and choose the coefficients $a_0,\ldots,a_{h_0-1}$ independently and uniformly in $\F_{3^d}$. Define
\[
 L(X)=\sum_{j=0}^{h_0-1}a_jX^{3^j},\qquad T=L-L^\top .
\]
The powers of Frobenius make $L$ an $\F_3$-linear map. On any $k\le h_0$ linearly independent inputs $w_1,\ldots,w_k$ over $\F_3$, its values are independent and uniform in $\F_{3^d}$. In fact, the coefficient-to-value map is linear over $\F_{3^d}$. Its first $k$ columns form the matrix $(w_i^{3^j})_{1\le i\le k,\,0\le j<k}$. A dependence among these columns would give a nonzero polynomial $\sum_{j<k}b_jX^{3^j}$ of degree at most $3^{k-1}$ that vanishes on all $3^k$ elements of the span of the $w_i$, by $\F_3$-linearity. This is impossible by the root bound. Hence the restriction of $L$ to any subspace of dimension at most $h_0$ has the same law as the restriction of a uniform $\F_3$-linear endomorphism.

Fix $k\le\ell$ inputs $u_1,\ldots,u_k$. Each character of $(Tu_1,\ldots,Tu_k)$ is indexed by $v_1,\ldots,v_k\in\F_3^d$ and has exponent
\[
 \sum_i v_i\cdot Tu_i
 =\sum_i\big(v_i\cdot Lu_i-Lv_i\cdot u_i\big).
\]
This exponent depends only on the restriction of $L$ to the span of the $u_i,v_i$, whose dimension is at most $\min(2k,d)\le h_0$. Thus each character mean agrees with the mean obtained from a uniform endomorphism $L$. The map $L\mapsto L-L^\top$ is linear and maps onto the alternating matrices, since $L=T/2$ maps to $T$ for every alternating $T$. Its output under a uniform endomorphism is therefore uniform on alternating matrices. Fourier inversion now gives the same joint law for the listed $Tu_i$ under the coefficient construction and under a uniform alternating matrix.

Membership of a word with split coordinates $(u,v)$ is the event $Tu=v$. Therefore the expectation of each product of at most $\ell$ membership indicators is the same for the two laws. Each $A_S^\ell$ is a linear combination of such products, and $(\zeta-1)^2$ is a polynomial of degree two in the membership indicators. Both moment bounds for uniform graphs therefore hold for the coefficient construction.

Choose an absolute $\kappa>0$ with $2^{\ell\kappa}\gamma<1$. For a uniform coefficient list, Markov's inequality gives
\[
 \Pr[\zeta<1/2]\le4\,\E(\zeta-1)^2,\qquad
 \Pr\!\left[\max_{S\ne\varnothing}|A_S|/K>2^{-\kappa n}/2\right]
 \le 2^{\ell(\kappa n+1)}\,\E\sum_{S\ne\varnothing}(A_S/K)^\ell .
\]
Both bounds tend to zero. Thus for every sufficiently large admissible $n$ there is a list with $\zeta\ge1/2$ and $|A_S|/|D|\le2^{-\kappa n}$ for all nonempty $S$. The constants can be chosen effectively from the displayed rate bounds and the finite subspace counts. Let $\mathcal C_n$ consist of $D(H_T)$ for all coefficient lists. Each such $H_T$ is a maximal totally isotropic subspace, so (i) and (ii) follow.

\paragraph{Deterministic enumeration.}
A candidate is described by its coefficient list of $h_0d\le64d$ ternary symbols. Enumerate these lists in lexicographic order. To test membership, find the split coordinates $(u,v)$ of a binary word using the fixed four-coordinate basis changes. For the $i$th standard coordinate vector $b_i\in\F_3^d$, compute
\[
 (Tu)_i=b_i\cdot Lu-Lb_i\cdot u.
\]
Compare each coordinate with $v_i$ in turn. This uses a constant number of field elements and counters, plus the list, in $O(n)$ bits of workspace. The field itself is computed by the irreducible-polynomial search of Section~\ref{sec:fields} in $3^{O(d)}$ time and $O(n)$ workspace. For each list and each binary mask, scan the $2^n$ words and add the signed membership indicators to an integer counter. The counter for the empty mask gives the size. One mask and one counter suffice at a time. There are at most $3^{64d}$ lists and $2^n$ masks, so the total time is $2^{O(n)}$ and the workspace is $O(n)$. This proves (iii).
\end{proof}

\section{Consequences and extensions}\label{sec:extensions}

\subsection{The Lee--Viola consequence}\label{sec:lee-viola}

Lee and Viola~\cite[Theorem~1.4(iv) and Section~2.5]{lv} give, for all sufficiently large $n$, a $\xi$-biased random word $Z\in\{0,1\}^n$ with $\xi=n^{-\gamma}$ for some absolute $\gamma>0$. The $\F_3$-span of $\{z\oplus z':z,z'\in\operatorname{supp}(Z)\}$ has dimension less than $n$. Taking a nonzero vector $c$ in its orthogonal complement gives $c\cdot(z\oplus z')=0$ for every such pair. On fair input, $\Pr[c\cdot\U_n=0]\le1/2$ because fixing all bits except one with a nonzero coefficient leaves at most one value of that bit that solves the equation.

Let $X\in\{0,1\}^{2n}$ be the pair encoding of $Z$ from Section~\ref{sec:pairs}. By \eqref{eq:pair-claim}, $X$ is $\xi$-biased and satisfies \eqref{eq:pbg} with error $2\xi/3$. Decoding the XOR of any two encoded words yields the XOR of their underlying words. Thus the reflection program for $c$, with blocks of length two, accepts every pairwise XOR in the support of $X$. Its acceptance probability on $\U_{2n}$ is $\Pr[c\cdot\U_n=0]\le1/2$ because the decoded word of $\U_{2n}$ is uniform.

The first hypothesis of the conjecture requires a uniform law on a set. We obtain one by fixing a table of distinct samples and indexing it with a uniform seed. Sample a table of $M$ independent copies of $X$, where $M$ is the least power of two at least $8n/\xi^2$. There are at most $4^n$ binary characters and $3\cdot9^n$ ternary residue indicators. For each test, Hoeffding's inequality for variables in $[-1,1]$ bounds the probability of an error greater than $\xi$ in the table average by $2e^{-M\xi^2/2}\le 2e^{-4n}$. The union bound over all the tests gives failure probability at most $2(4^n+3\cdot9^n)e^{-4n}=o(1)$.

Each encoded word determines its $n$ fair share bits, so each atom has probability at most $2^{-n}$. The probability of a repeated entry is at most $\binom M2 2^{-n}=o(1)$, since $M=O(n^{1+2\gamma})$. Thus some table has distinct entries and approximates all the tests. Index it using $\log M=O(\log n)$ bits. The resulting nonuniform generator is $2\xi$-biased and satisfies \eqref{eq:pbg} with error at most $\xi+2\xi/3$. Its support is contained in that of $X$, so the reflection program still accepts every pairwise XOR. Using the generator for both summands gives a counterexample at length $2n$ with error $2n^{-\gamma}$ in the hypotheses and acceptance gap at least $1/2$.

\subsection{A precision bound for two independent summands}\label{sec:precision}

Let $X,X'$ be independent $\delta$-biased random words in $\{0,1\}^N$. Their laws may differ. For an event with indicator $f$ and probability $p=\E f(\U_N)$ under uniform input, we have
\begin{equation}\label{eq:precision-bound}
 \left|\E f(X\oplus X')-p\right|
 \le \delta^2\sqrt{(2^N-1)p(1-p)}.
\end{equation}
Indeed, write $\widehat f(a)=\E[f(\U_N)(-1)^{a\cdot\U_N}]$ for $a\in\F_2^N$. Walsh inversion and independence give
\[
 \E f(X\oplus X')=\sum_a\widehat f(a)\,\E(-1)^{a\cdot X}\,\E(-1)^{a\cdot X'}.
\]
The term $a=0$ equals $p$. Each other term has absolute value at most $\delta^2|\widehat f(a)|$. By Parseval, $\sum_{a\ne0}\widehat f(a)^2=\E[f(\U_N)^2]-p^2=p(1-p)$. Cauchy--Schwarz over the $2^N-1$ nonzero indices gives \eqref{eq:precision-bound}.

In particular, a distinguishing gap of at least $\Delta>0$ requires $\delta\ge (4\Delta^2/(2^N-1))^{1/4}$, since $p(1-p)\le1/4$. If $f(X\oplus X')=1$ almost surely and $p\le1/2$, then $p>0$ and \eqref{eq:precision-bound} gives the sharper inequality $\delta^4\ge (1-p)/((2^N-1)p)\ge1/(2^N-1)$. Thus a constant gap forces $\log(1/\delta)\le N/4+O(1)$. Theorem~\ref{thm:iid} attains linear growth of $\log(1/\delta)$ in $N$.

\subsection{Polynomial residue tests}

A random word $X\in\{0,1\}^N$ \emph{$\delta$-fools} a test $P:\{0,1\}^N\to\mathbb Z_q$ if
\[
 \frac12\sum_{a\in\mathbb Z_q}\big|\Pr[P(X)=a]-\Pr[P(\U_N)=a]\big|\le\delta.
\]
For a \emph{polynomial residue test}, $P$ is a polynomial over $\mathbb Z_q$ evaluated on bits. Its degree is that of its multilinear representative, obtained via $x_i^2=x_i$. This representative is unique over every $\mathbb Z_q$. Evaluating at the indicator vector of $S\subseteq[N]$ gives the sum of the coefficients indexed by subsets of $S$, so one can recover the coefficient of $S$ by subtracting those of its proper subsets in increasing order of set size. For fixed degree and modulus, a generator is \emph{explicit} if one deterministic algorithm evaluates each output bit in time polynomial in $N$ and $1/\delta$, given $N$, $\lceil\log_2(1/\delta)\rceil$, the seed and the coordinate.

\begin{theorem}[Polynomial residue tests on identical copies]\label{thm:poly-iid}
Fix integers $d\ge1$ and $q\ge2$. There are constants $\alpha_{d,q},c_{d,q}>0$ such that the following holds for all sufficiently large $N$. For each applicable row and each $\delta$ in its stated range, there is an explicit injective map $G:\{0,1\}^r\to\{0,1\}^N$ with $r=O_{d,q}(\log(N/\delta))$ and the properties below. Let $X$ and $X'$ be its outputs on independent uniform seeds.
\begin{enumerate}
\item[(a)] $X$ is $\delta$-biased and fools linear sums modulo three with error $\delta$ as in \eqref{eq:pbg}.
\item[(b)] An ordered width-three permutation branching program accepts $G(s)\oplus G(t)$ for every pair of seeds $s,t\in\{0,1\}^r$ and accepts $\U_N$ with probability $1/3+o(1)$ as $N\to\infty$.
\item[(c)] The random words listed in the last column $\delta$-fool every polynomial of degree at most $d$ over $\mathbb Z_q$.
\end{enumerate}
\par\smallskip
{\normalfont\noindent
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}X c >{\raggedright\arraybackslash}p{0.30\linewidth}@{}}
\toprule
\textbf{Degree and modulus} & \textbf{Range of $\delta$} & \textbf{Words in (c)} \\
\midrule
\hyperlink{poly-general-draw}{All $d,q$} & $N^{-\alpha_{d,q}}\le\delta\le 1/2$ & $X$ and $X\oplus X'$ \\
\hyperlink{poly-odd-draw}{Odd $q$}, or \hyperlink{poly-linear-draw}{$d=1$ and any $q$} & $2^{-c_{d,q}N}\le\delta\le 1/2$ & $X$ and $X\oplus X'$ \\
\hyperlink{poly-quadratic-xor}{$d=2$ and $q=2u$ with $u$ odd (including $u=1$)} & $2^{-c_{2,q}N}\le\delta\le 1/2$ & $X\oplus X'$ \\
\bottomrule
\end{tabularx}\par}
\end{theorem}

The first column links to the corresponding proofs in Appendix~\ref{sec:poly-iid}. For the first two rows, the bound for $X$ gives the same bound for $X\oplus X'$ by conditioning on $X'$, since a fixed XOR preserves polynomial degree and the uniform input law. The last row bounds the error on the XOR directly using the translated-difference estimate.

\subsection{Different summands}

\begin{theorem}[Different summands]\label{thm:different}
There is an absolute constant $c_0>0$ such that the following holds for all sufficiently large $N$ and all $\delta$ with $2^{-c_0\sqrt N}\le\delta\le1/2$. Put $b=\lceil\log_2(1/\delta)\rceil+8$, $n=8b$ and $m=64(b+\lceil\log_2(2n)\rceil)$. There are maps $G_1,G_2:\{0,1\}^r\to\{0,1\}^N$ with $r=O(\log(N/\delta))$ satisfying the following properties.
\begin{enumerate}
\item[(a)] $G_1(\U_r)$ is uniform on a $\delta$-biased set, and $G_2(\U_r)$ fools linear sums modulo three with error $\delta$ as in \eqref{eq:pbg};
\item[(b)] the reflection program $B_{n,m}$ accepts $G_1(s_1)\oplus G_2(s_2)$ for all seeds $s_1,s_2$, and $\Pr[B_{n,m}(\U_N)=1]=p_n$ with $|p_n-1/3|\le2^{1-n}/3$;
\item[(c)] each output bit is computable in time polynomial in $N$ and $1/\delta$ and workspace $O(\log(N/\delta))$.
\end{enumerate}
Moreover, for fixed integers $d\ge1$ and $q\ge2$, there is $c'_{d,q}>0$ such that for all sufficiently large $N$ and $2^{-c'_{d,q}\sqrt N}\le\delta\le1/2$, there are explicit maps with a common seed length $r=O_{d,q}(\log(N/\delta))$ that satisfy (a) and (b) for suitable $n,m=O_{d,q}(\log(2/\delta))$. For independent uniform seeds $S_1,S_2$, the XOR $G_1(S_1)\oplus G_2(S_2)$ also $\delta$-fools every polynomial of degree at most $d$ over $\mathbb Z_{\operatorname{lcm}(6,q)}$. In particular, it $\delta$-fools all these tests modulo $q$ and all linear sums modulo six.
\end{theorem}

The proof in Appendix~\ref{sec:different-proof} places the first source in the program's accepting set and the second source in the subspace of words with every block parity even. It shows that these support constraints force $n,m=\Omega(\log(1/\delta))$ as $\delta\to0$. Since $nm\le N$, they imply $\log(1/\delta)=O(\sqrt N)$. Appendix~\ref{app:extensions} proves both extension theorems. Their polynomial guarantees use the generator of Lee, Lovett, Nareddy, and Viola~\cite[Theorem~1.1]{llnv} for padding and prescribed-parity blocks.

\appendix
\section{Proofs of the extensions}\label{app:extensions}

\subsection{Tools}\label{sec:poly-tools}

The polynomial-test constructions first choose the active block parities, which determine the program's decision. The tools in this subsection fill the blocks and padding using a short-seed tape and encode the seed in a tag. Their error estimates let us compare the output to the ideal law with uniform filling in each prescribed parity fiber and independent fair padding.

For deterministic evaluation, set the internal error budgets using $2^{-\lceil\log(1/\delta)\rceil}\in(\delta/2,\delta]$ in place of $\delta$. When a sampler needs a dyadic tolerance, round its budget down in the same way. Each rounding increases the corresponding log-precision by at most one. The constants in the stated error ranges allow for this slack for all sufficiently large $N$.

\paragraph{Conventions.}
Write $e_q(a)=\exp(2\pi i a/q)$ using any integer representative of $a$. The \emph{phase discrepancy} of $F=e_q(P)$ on $X$ is $|\E F(X)-\E F(\U_N)|$. If each phase $e_q(jP)$, $1\le j<q$, has discrepancy at most $\epsilon$, Fourier inversion bounds each residue probability error by $(q-1)\epsilon/q$. Summing over the $q$ residues and dividing by two gives total variation at most $(q-1)\epsilon/2$. Conversely, total variation at most $\epsilon$ gives phase discrepancy at most $2\epsilon$.

If $q\mid M$, lift a polynomial modulo $q$ to one of the same degree modulo $M$ by lifting its coefficients. Reducing its output modulo $q$ recovers the original test, and this reduction contracts total variation. Also, if $X$ fools all degree-at-most-$d$ tests modulo $q$ with error $\delta$, the same holds for $X\oplus Y$ for every independent $Y$. Given $Y=y$, the test on $X$ is $x\mapsto P(x\oplus y)$, which has degree at most $d$ and the same law as $P$ under uniform input. Averaging over $y$ preserves the error bound.

Write $\chi_T(x)=(-1)^{\sum_{i\in T}x_i}$ for a binary character. For odd $u$ and a polynomial $P$ over $\mathbb Z_u$, call $\chi_Te_u(P)$ a \emph{mixed phase}. If $2u\mid M$, this is $e_M\big((M/2)\sum_{i\in T}x_i+(M/u)P\big)$, a phase of degree at most $\max(1,\deg P)$ modulo $M$.

\begin{appendixlemma}[{\cite[Theorem~1.1]{llnv}}]\label{lem:tape}
Fix integers $d\ge1$ and $M\ge2$. For $L\ge1$ and $0<\tau\le1/2$, there is a generator from $O_{d,M}(\log(L/\tau))$ uniform seed bits to $L$ bits $X$ such that $f(X)$ and $f(\U_L)$ have total variation distance at most $\tau$ for every polynomial $f$ of degree at most $d$ over $\mathbb Z_M$. For fixed $d,M$, each coordinate is evaluable in time polynomial in $L$ and $1/\tau$ from the seed and the dyadic precision parameter.
\end{appendixlemma}

Use the cited construction with input alphabet $\{0,1\}$ and error $\tau/2$. For fixed degree and modulus, its reductions use a constant number of coordinatewise sums and reductions of explicit small-bias sources and prime-field polynomial generators. These sources and reductions can be evaluated in time polynomial in $L$ and $1/\tau$. If the sampler uses uniform seed symbols in a fixed nonbinary alphabet, index the joint seed set by the rule in Section~\ref{sec:iid} within total variation $\tau/2$. This takes $O_{d,M}(\log(L/\tau))$ bits, and contraction under evaluation adds at most $\tau/2$ to the residue error.

\paragraph{Filling parity fibers.}
To fill a block of length $m$ with a prescribed parity $y$, take tape bits $v_1,\ldots,v_{m-1}$, put $v_0=0$ and $v_m=y$, and emit $v_{j-1}\oplus v_j$ for $1\le j\le m$. Each internal $v_j$ is the XOR of the first $j$ emitted bits, so a fair tape fills the fiber of $y$ uniformly. Unrestricted padding positions copy further tape bits. For fixed prescribed parities, each emitted bit is a polynomial of degree at most two over $\mathbb Z$ in the tape bits, since $a\oplus b=a+b-2ab$. A polynomial of degree at most $d$ over $\mathbb Z_M$ in the emitted bits is therefore a polynomial of degree at most $2d$ in the tape bits. Lemma~\ref{lem:tape} with degree $2d$, planned for $N$ tape bits, thus replaces a fair tape at total variation cost $\tau$ for every such test, uniformly in the prescribed parities, using $O_{d,M}(\log(N/\tau))$ seed bits.

\paragraph{A box-average inequality.}
Let $x_i$ be independent uniform inputs in finite sets $D_i$, and let $x_i^{(0)},x_i^{(1)}$ be independent copies for every $i\in[k]$. Write $x^{(\epsilon)}=(x_1^{(\epsilon_1)},\ldots,x_k^{(\epsilon_k)})$ and let $\mathcal C$ be complex conjugation. Define
\[
 R_k(F)=\E\prod_{\epsilon\in\{0,1\}^k}\mathcal C^{|\epsilon|}F(x^{(\epsilon)}).
\]
For $|g_i|=1$ and $g_i$ independent of the $i$th argument as a function, $|\E F\prod_i g_i|\le R_k(F)^{1/2^k}$. Indeed, $R_k(F\prod_i g_i)=R_k(F)$ because the factors from $g_i$ cancel in corner pairs along direction $i$. For an arbitrary $H$, taking the expectation over the two copies of $x_k$ expresses $R_k(H)$ as an average squared modulus. Jensen's inequality gives
\[
 R_k(H)\ge\big|\E_{x_k}R_{k-1}(H(\cdot,x_k))\big|^2.
\]
Starting from $R_1(H)=|\E H|^2$, induction and convexity of $|\cdot|^{2^{k-1}}$ give $R_k(H)\ge|\E H|^{2^k}$. This is the complex box inequality of~\cite[Lemmas~3.4 and~3.5]{vw}, in the form used below.

\begin{appendixlemma}[Field-product tag]\label{lem:field-tag}
Fix integers $d\ge1$ and $M\ge2$. Let a core output be a function of a uniform seed $s\in\{0,1\}^{r'}$. Let $a\ge\max(1,r')$ be an integer. Choose $t_1,\ldots,t_{d+1}$ independently and uniformly in $\F_{2^a}$, independently of $s$. Let $\pi:\F_{2^a}\to\F_2^{r'}$ be a fixed surjective $\F_2$-linear map, such as projection onto the first $r'$ coefficient bits in the polynomial basis. Append to the core the tag $(t_1,\ldots,t_{d+1},v)$ of length $(d+1)a+r'$, where $v=s\oplus\pi(t_1\cdots t_{d+1})$. The tag determines $t_1,\ldots,t_{d+1}$ and $s$, so the map $(s,t)\mapsto(\text{core},\text{tag})$ is injective. Moreover, for every fixed $s$ and every polynomial $P$ of degree at most $d$ over $\mathbb Z_M$ in the tag bits,
\[
 \Big|\E\big[e_M(P(\mathrm{tag}))\,\big|\,s\big]-\E\,e_M(P(\U_{(d+1)a+r'}))\Big|\le(2^{r'}-1)\big(d\,2^{-a}\big)^{1/2^{d+1}}.
\]
For $0<\tau\le1/2$, choosing $a=2^{d+1}(r'+\lceil\log(1/\tau)\rceil)+\lceil\log(d+1)\rceil$ makes the right side at most $\tau$.
\end{appendixlemma}

\begin{proof}
The tag gives $t_1,\ldots,t_{d+1}$ and then $s=v\oplus\pi(t_1\cdots t_{d+1})$. Fix $s$ and write $k=d+1$. Relative to a uniform tag, the conditional law of the tag has density $2^{r'}1[v=s\oplus\pi(t_1\cdots t_k)]=\sum_{w\in\F_2^{r'}}(-1)^{w\cdot(v\oplus s\oplus\pi(t_1\cdots t_k))}$. The term $w=0$ gives the expectation under a uniform tag. For $w\ne0$, the functional $w\cdot\pi$ is nonzero, so $w\cdot\pi(x)=\Tr(c_wx)$ for some $c_w\ne0$ in $\F_{2^a}$. Fix $v$ as well. Then the term for $w$ is, up to a sign, the expectation over independent uniform $t_1,\ldots,t_k$ of $e_M(P)\cdot(-1)^{\Tr(c_wt_1\cdots t_k)}$, where $P$ now depends only on the bits of $t_1,\ldots,t_k$. Each monomial of $P$ has at most $d=k-1$ variables, so it misses at least one of the $k$ blocks $t_1,\ldots,t_k$. Group the factors of $e_M(P)$ into functions $g_1,\ldots,g_k$ of modulus one, where $g_i$ does not depend on $t_i$. By the box inequality above, the absolute expectation is at most the $2^k$th root of
\[
 \E\prod_{\epsilon\in\{0,1\}^k}(-1)^{\Tr(c_w\,t_1^{(\epsilon_1)}\cdots t_k^{(\epsilon_k)})}
 =\E\,(-1)^{\Tr(c_w\prod_{i=1}^k(t_i^{(0)}+t_i^{(1)}))},
\]
where $t_i^{(0)},t_i^{(1)}$ are independent copies of $t_i$. Averaging over the last difference $t_k^{(0)}+t_k^{(1)}$, which is uniform, gives the probability that $\prod_{i<k}(t_i^{(0)}+t_i^{(1)})=0$. This probability is $1-(1-2^{-a})^{k-1}\le(k-1)2^{-a}=d\,2^{-a}$. Summing over the $2^{r'}-1$ nonzero $w$ proves the displayed bound. For the stated $a$, we have $d\,2^{-a}\le2^{-2^{d+1}(r'+\log(1/\tau))}$, so the bound is at most $2^{r'}\cdot2^{-r'}\tau=\tau$.
\end{proof}

\paragraph{Using the tape and the tag.}
Use the tape to fill the prescribed parity fibers and padding, or just the padding in the degree-one case of Theorem~\ref{thm:poly-iid}. Tag the core seed by Lemma~\ref{lem:field-tag} in the last positions, which the program ignores. To bound the error on a phase $e_M(P)$ of degree at most $d$, first fix the core seed so that the restriction of $P$ to the tag bits still has degree at most $d$. Replacing the tag by independent fair bits costs at most $\tau$ in phase. Next fix the fair tag bits and the prescribed block parities. In the degree-one case also fix the active shares. All of these are independent of the tape. The resulting test has degree at most $2d$ in the tape bits by the parity-filling calculation, or at most one when the tape is used only for the degree-one padding. Replacing the tape by a fair one costs at most $2\tau$ in phase, by its total variation guarantee on this test. Averaging over the fixed data gives a combined phase cost of at most $3\tau$. The tape is planned for length $N$, and the seed used to sample the parity vector does not depend on the padding length. Thus the core seed length $r'=O_{d,M}(\log(N/\tau))$ is known before the tag positions are reserved, and the tag has length and seed length $O_{d,M}(\log(N/\tau))$. The construction is injective, hence uniform on its image.

\subsection{Proof of Theorem~\ref{thm:poly-iid}}\label{sec:poly-iid}

Throughout, $\widehat g(S)=\E[g(\U_L)\chi_S(\U_L)]$ denotes the normalized binary Fourier coefficient of a function $g$ on $\{0,1\}^L$.

\paragraph{Odd phases on parity fibers.}
We need two estimates. The first controls an odd phase multiplied by an arbitrary binary character when the parity vector is small-bias. The second controls an odd phase alone for any prescribed parity vector when the blocks are long. Both follow from the same exponential-sum bound.

\begin{appendixlemma}\label{lem:chatt}
For every odd $u\ge3$ and every $d\ge0$ there is $\lambda=\lambda_{d,u}\in(0,1)$ such that, for every $s\ge1$ and every polynomial $P$ of degree at most $d$ over $\mathbb Z_u$ in $s$ Boolean variables,
\[
 \Big|\E\big[e_u(P(\U_s))(-1)^{\sum_i(\U_s)_i}\big]\Big|\le\lambda^s .
\]
\end{appendixlemma}

This is~\cite[ECCC Revision~1, Lemma~13]{chatt} with coprime moduli $u$ and two. Equation~(23) there uses a normalized expectation with the conjugate phase convention. The degree-zero expectation vanishes for $s\ge1$, so one can take the base $\mu_0=1/2$ in the proof of that lemma. Its recurrence gives the effective choice $\lambda=\exp(-1/[2(u2^{u-1})^d])$.

Let $n$ consecutive blocks have $m$ bits each. Given a parity vector $Y\in\{0,1\}^n$, fill the blocks independently and uniformly in the fibers of $Y$. Write $W(J)$ for the union of the blocks with indices in $J\subseteq[n]$. Let $g=e_u(P)$ with $u\ge3$ odd and $\deg P\le d$, as a function of the $nm$ active bits. For every nonempty mask $S$ of active positions, fixing the coordinates outside $S$ leaves a polynomial of degree at most $d$ in the bits of $S$, so Lemma~\ref{lem:chatt} and averaging give
\[
 |\widehat g(S)|\le\lambda^{|S|},\qquad \lambda=\lambda_{d,u}.
\]
This also holds for $S=\varnothing$ since $|g|\le1$.

Fix a mask $T$ of active positions. For a fixed parity vector $y$, let $h(y)$ be the expectation of $\chi_Tg$ under uniform filling with parities $y$. Under fair input the parity vector is uniform, and its character indexed by $J$ is the input character $\chi_{W(J)}$. Thus $\widehat h(J)=\E[\chi_Tg\,\chi_{W(J)}]=\widehat g(T\mathbin\triangle W(J))$, where the expectation is over fair active bits. For a $\xi$-biased parity vector $Y$, the constant term of the Fourier expansion of $h$ cancels when we subtract the uniform expectation. The resulting discrepancy is $|\sum_{J\ne\varnothing}\widehat h(J)\E(-1)^{\sum_{i\in J}Y_i}|$, which is at most
\begin{equation}\label{eq:odd-fiber}
 \xi\sum_{J\ne\varnothing}|\widehat g(T\mathbin\triangle W(J))|
 \le \xi\prod_{i=1}^n(\lambda^{m_i}+\lambda^{m-m_i})
 \le \xi(1+\lambda^m)^n ,
\end{equation}
where $m_i$ is the number of positions of $T$ in block $i$. The first inequality uses $|T\mathbin\triangle W(J)|=\sum_{i\in J}(m-m_i)+\sum_{i\notin J}m_i$, and the second uses $(1-\lambda^{m_i})(1-\lambda^{m-m_i})\ge0$. If the law also has independent fair padding, fix the padding bits first; the bound is unchanged.

A second bound holds for $T=\varnothing$ and an arbitrary law of $Y$. For each fixed parity vector, replace the fiber fill of one block at a time by fair bits. Relative to fair bits, the uniform law on a fiber of one block has density $1\pm\chi_{\rm block}$; after fixing all bits outside the block, Lemma~\ref{lem:chatt} with $s=m$ bounds each step by $\lambda^m$. Hence the phase discrepancy of $g$ is at most $n\lambda^m$ for every law of $Y$. Finally, a binary character of the active positions has conditional mean zero given $Y$ if it contains some but not all positions of a block, and is a character of $Y$ otherwise; a binary character involving fair padding has mean zero.

\paragraph{Exponential precision on an individual draw for odd $q$.}\hypertarget{poly-odd-draw}{}
Let $q$ be odd. Put $u=\operatorname{lcm}(3,q)$ and $\lambda=\lambda_{d,u}$. Fix an effective rational $0<\kappa'<\kappa$ from Lemma~\ref{lem:isotropic} and an integer $m\ge1$ with $1+\lambda^m<2^{\kappa'/2}$. Given a dyadic tolerance $\tau$, choose the least multiple of four $n\ge\lceil\log N\rceil$ with $\kappa'n\ge2\log(1/\tau)$. This is an exact rational comparison and gives $n=O(\log(N/\tau))$.

Use the integer test of Section~\ref{sec:iid} to find the first $D\in\mathcal C_n$ whose parity sums over nonzero masks have absolute value at most $|D|2^{-\lceil\kappa'n\rceil}$. Since $\kappa'<\kappa$, we have $\lceil\kappa'n\rceil\le\kappa n$ for large $n$, so Lemma~\ref{lem:isotropic}(ii) guarantees such a set. Sample $Z$ from $D$ by dyadic indexing within total variation $\tau$, take $Y$ to be its consecutive differences, fill the parity fibers with the tape at modulus $2u$, and append the field-product tag.

For exact uniform $Z$ on $D$, the consecutive differences preserve binary bias. Hence \eqref{eq:odd-fiber} bounds the ideal discrepancy of every mixed phase $\chi_Te_u(P)$ with $\deg P\le d$ by $2^{-\kappa'n}(1+\lambda^m)^n\le\tau$. Indexing adds at most $2\tau$ and the tape and tag add at most $3\tau$, so every such phase has discrepancy at most $6\tau$. For the odd-modulus case of the theorem, take the largest dyadic $\tau\le\delta/(100u)$. Fourier inversion gives the residue guarantee modulo $q$. Taking $P=0$ gives binary bias at most $6\tau<\delta$, and taking $T=\varnothing$ and $P$ linear gives \eqref{eq:pbg}, since $3\mid u$. The $O_{d,q}(\log(N/\delta))$ active and tag lengths fit for the stated range on decreasing $c_{d,q}$. By Lemma~\ref{lem:isotropic}(i) the program accepts every pairwise XOR. Its uniform acceptance is $p_n$ in \eqref{eq:pn}, which tends to $1/3$ since $n\ge\lceil\log N\rceil$.

\paragraph{Exponential precision on an individual draw for $d=1$.}\hypertarget{poly-linear-draw}{}
For $d=1$ and arbitrary $q$, run the decoded-word sampler of Section~\ref{sec:decoded-sampler} with target $\tau$ to obtain $Z$ of bias at most $\tau$. Use the two-bit encoding of Section~\ref{sec:pairs}. Every phase of a linear polynomial, at any modulus, is a product of unary functions of modulus one, so by \eqref{eq:pair-claim} the active pairs have phase discrepancy at most $\tau$. Fill the padding using the necessary prefix of an independent tape from Lemma~\ref{lem:tape}, planned for $N$ bits with degree one, modulus $M=\operatorname{lcm}(6,q)$ and residue error $\tau$, and add the field-product tag with phase error $\tau$. The total phase discrepancy of every linear phase modulo $M$ is at most $\tau+2\tau+\tau=4\tau$. Taking $\tau=\delta/(100M)$, with the rounding in Section~\ref{sec:poly-tools}, gives the residue guarantees modulo $2$, $3$ and $q$, hence binary bias at most $\delta$ and \eqref{eq:pbg}. The seed, active and tag lengths are $O_q(\log(N/\delta))$, so the active pairs and tag fit for small enough $c_{1,q}$. The construction uses $n\ge\lceil\log N\rceil$ and Lemma~\ref{lem:isotropic}(i), so Section~\ref{sec:existence} gives part~(b).

\paragraph{Adding binary small-bias sources.}
For $F:\{0,1\}^L\to\mathbb C$ and $y,y'\in\{0,1\}^L$, the \emph{translated difference} of $F$ is the function $x\mapsto F(x\oplus y)\overline{F(x\oplus y')}$. We use the following estimate. Let $F$ have modulus one on $\{0,1\}^L$, let $V$ be an $\eta$-biased random word, and let $U$ be an independent random word such that, for all $y,y'\in\{0,1\}^L$, the function $x\mapsto F(x\oplus y)\overline{F(x\oplus y')}$ has phase discrepancy at most $\epsilon$ on $U$. Then, for uniform $H$,
\begin{equation}\label{eq:poly-derivative}
 |\E F(U\oplus V)-\E F(H)|\le(4\epsilon+\eta^2)^{1/2}.
\end{equation}
Put $\sigma=\mathcal L(V)-\mathcal L(H)$, so $\|\sigma\|_1\le2$, and write $J(x)=\int F(x\oplus y)\,d\sigma(y)$. By independence and invariance of the uniform law under XOR by a fixed word, the left side of \eqref{eq:poly-derivative} is $|\E J(U)|$. Jensen bounds its square by
\[
 \E|J(U)|^2
 =\iint \E[F(U\oplus y)\overline{F(U\oplus y')}]\,
       d\sigma(y)\,d\sigma(y').
\]
Replacing $U$ by $H$ changes the integral by at most $\epsilon\|\sigma\|_1^2\le4\epsilon$. By Walsh orthogonality the integral for $H$ is $\sum_a|\widehat F(a)|^2|\widehat\sigma(a)|^2$, where $\widehat\sigma(a)=\E\chi_a(V)-\E\chi_a(H)$. This coefficient vanishes at zero and has modulus at most $\eta$ elsewhere. Parseval thus bounds the integral by $\eta^2$. The same proof works on $\F_3^L$ using addition and additive characters. For related small-bias convolution arguments see~\cite[Lemma~3]{viola} and~\cite[proof of Lemma~4.4]{llnv}.

\paragraph{Exponential precision on the XOR for quadratics modulo $2u$.}\hypertarget{poly-quadratic-xor}{}
For $q=2$, the quadratic guarantee also follows by applying Viola's theorem on the sum of two small-bias sources~\cite[Theorem~2]{viola} to the XOR in Theorem~\ref{thm:iid}. Taking the bias parameter there to be $(\delta/16)^2$ gives quadratic phase discrepancy at most $\delta$, and thus total variation distance at most $\delta/2$ for the binary residue. This choice is available down to exponential precision by taking the constant in the lower endpoint small enough. For odd $u>1$, a translated difference can contain both a binary character and a quadratic phase modulo $u$. The mixed-phase estimate controls their product.

Let $q=2u$ with $u$ odd and $d=2$. Put $u'=\operatorname{lcm}(3,u)$ and run the construction for odd moduli above with modulus $u'$, degree $2$ and the largest dyadic $\tau\le\zeta/6$, where $\zeta=(\delta/(10u'))^2$. The generator is the same one used for odd moduli, so the reflection program and its acceptance probabilities carry over to this case. Each output has binary bias at most $\zeta$, and every mixed phase $\chi_Te_{u'}(P)$ with $\deg P\le2$ has discrepancy at most $\zeta$.

To bound a quadratic test on the XOR, choose integers $\alpha,\beta$ such that $\alpha u+2\beta=1$. Then $e_{2u}(P)=(-1)^{\alpha P}e_u(\beta P)$, with the second factor identically one when $u=1$. For a quadratic $P$ and fixed $y,y'$, the polynomial $P(x\oplus y)-P(x\oplus y')$ reduces modulo two to an affine function of $x$, because the quadratic terms of the two translates agree modulo two. Its reduction modulo $u$ has degree at most two, and a phase modulo $u$ can be written modulo $u'$ by multiplying its coefficients by $u'/u$. Hence every translated difference of $e_{2u}(P)$ is a constant of modulus one times a mixed phase $\chi_Te_{u'}(P')$ with $\deg P'\le2$. Applying \eqref{eq:poly-derivative} to two independent outputs gives phase discrepancy at most $(4\zeta+\zeta^2)^{1/2}\le3\sqrt\zeta$ on their XOR. The same bound applies to each $e_{2u}(jP)$, so Fourier inversion bounds the total variation error modulo $2u$ by $(2u-1)\cdot3\sqrt\zeta/2<\delta$. Taking the odd phase to be a linear phase modulo three in the mixed-phase bound gives \eqref{eq:pbg} by Fourier inversion, since $3\mid u'$. Together with the binary bias bound this gives part~(a). Since $\log(1/\tau)=O_q(\log(1/\delta))$, the seed length is $O_q(\log(N/\delta))$, and the construction fits for $\delta\ge2^{-c_{2,q}N}$ after decreasing $c_{2,q}$.

\paragraph{Inverse-polynomial precision on an individual draw for all $d,q$.}\hypertarget{poly-general-draw}{}
Put $M=\operatorname{lcm}(6,q)=2^{\nu}u$ with $u$ odd, and $k=d+\nu$. By the Chinese remainder theorem, a phase $e_M(P)$ with $\deg P\le d$ is a product of a phase $e_{2^\nu}(P_2)$ and an odd phase $e_u(P_u)$, with $\deg P_2,\deg P_u\le d$. Translated differences of an odd phase of degree at most $d$ are odd phases of degree at most $d$, because a fixed XOR complements bits. For the $2$-power factor, write $P_2$ in multilinear form over $\mathbb Z$ modulo $2^\nu$, and define the \emph{weight} of a nonconstant monomial with coefficient of $2$-adic valuation $v<\nu$ and $j$ variables as $j+\nu-1-v\ge1$. In $P_2(x\oplus y)-P_2(x\oplus y')$, the coefficient of a monomial's own variable set is $0$ or $\pm2$ times the original coefficient, which raises the valuation by one, and every other monomial it produces has fewer variables and a coefficient divisible by the original one. Since the $2$-adic valuation of a sum is at least the least valuation of its terms, the maximum weight of the nonconstant monomials drops by at least one. It is at most $d+\nu-1=k-1$ initially, so after $k-1$ translated differences the $2$-power factor is constant.

Suppose that a random word $V$ is $\eta$-biased and that every odd phase of degree at most $d$ modulo $u$ has phase discrepancy at most $\eta$ on $V$. Let $V_1,\ldots,V_k$ be independent copies. Apply \eqref{eq:poly-derivative} $k-1$ times, peeling off one copy at a time. At depth $k-1$ the tested functions are constants times odd phases of degree at most $d$, fooled with error $\eta$ by one copy. Each level replaces an error bound $\epsilon$ by $(4\epsilon+\eta^2)^{1/2}$. Hence $V_1\oplus\cdots\oplus V_k$ has phase discrepancy $O_k(\eta^{1/2^{k-1}})$ on every phase $e_M(P)$ with $\deg P\le d$.

An individual output of the final generator will combine $k$ decoded words. The XOR of two such outputs will therefore have a decoded word that is an XOR of $2k$ words. This is the arity of the relation we need from Lemma~\ref{lem:multi-kernel}.

Take $n=\lfloor\sqrt N\rfloor$ and apply that lemma with this $k$, obtaining a law on $\{0,1\}^n$ with bias at most $\eta=2n^{-1/(32k)}$ and a vector $c$. Let $Z_1,\ldots,Z_k$ be independent samples of this law. Consider $k$ independent \emph{ideal} words: word $\ell$ has the consecutive differences of $Z_\ell$ as block parities and is filled uniformly in that fiber, with fair padding. Use blocks of length $m=\lceil C_{d,q}\log n\rceil$, where $C_{d,q}$ is large enough that $n\lambda_{d,u}^m\le\eta$. By the bounds for odd phases on parity fibers, each ideal word has binary bias at most $\eta$ and odd-phase discrepancy at most $n\lambda^m\le\eta$. Hence the XOR of the $k$ ideal words has phase discrepancy $O_k(\eta^{1/2^{k-1}})$ on every phase $e_M(P)$ with $\deg P\le d$.

Conditional on $Z_1,\ldots,Z_k$, this XOR is uniform on the fiber whose parities are the consecutive differences of $Z_1\oplus\cdots\oplus Z_k$, because the fibers are cosets of one $\F_2$-linear subspace. The generator therefore samples $Z_1,\ldots,Z_k$, forms their XOR, fills that single fiber with the tape at modulus $M$, and adds the field-product tag, both with dyadic tolerance $\tau=2^{-\lceil\log(1/\eta)\rceil}\le\eta$. Its phase discrepancy modulo $M$ is at most $O_k(\eta^{1/2^{k-1}})+3\eta=O_k(n^{-1/(32k\,2^{k-1})})$. The active length is $O_{d,q}(\sqrt N\log N)$, the tag length is $O_{d,q}(\log N)$, and the seed length is $O_{d,q}(\log N)$.

For two independent outputs, the decoded word of the XOR is the XOR of $2k$ independent samples of the law of Lemma~\ref{lem:multi-kernel}. The reflection program for $c$ (Section~\ref{sec:existence}) ends in state $c\cdot z=0$ for every pair of outputs. On uniform input its acceptance probability tends to $1/3$ by Lemma~\ref{lem:multi-kernel}. Fourier inversion and reduction from $M$ to $q$, $2$ and $3$ give part~(c) for one output, binary bias via the frequency $M/2$ of each binary character, and \eqref{eq:pbg}. Since $n\ge\sqrt N/2$, the errors just obtained are $O_{d,q}(N^{-1/(64k\,2^{k-1})})$. Taking $0<\alpha_{d,q}<1/(64k\,2^{k})$ makes them at most $\delta$ throughout the first row for large $N$. Part~(c) for the XOR follows from the fixed-translate invariance in Section~\ref{sec:poly-tools}.

\paragraph{Explicitness.}
The exponential-precision constructions search for a set from Lemma~\ref{lem:isotropic} and sample it by dyadic unranking. Both steps take time $2^{O(n)}$ up to polynomial factors, with $n=O_{d,q}(\log(N/\delta))$. The inverse-polynomial construction instead uses $n=\lfloor\sqrt N\rfloor$ and evaluates the $k$ decoded-word samples using Lemma~\ref{lem:multi-kernel} in time $n^{O_k(1)}$ per coordinate. It uses the vector $c$ from that lemma only to specify the distinguisher. In each case the tape and tag use seed length $O_{d,q}(\log(N/\delta))$ and have evaluation cost polynomial in $N$ and $1/\delta$ by Lemmas~\ref{lem:tape} and~\ref{lem:field-tag} and the field arithmetic of Section~\ref{sec:fields}. This proves Theorem~\ref{thm:poly-iid}.

\subsection{A short seed for a ternary relation on many XOR summands}

\begin{appendixlemma}\label{lem:multi-kernel}
Fix $k\ge1$. For all sufficiently large $n$ there are an explicit generator with $O_k(\log n)$ seed bits whose output $V\in\{0,1\}^n$ is $2n^{-1/(32k)}$-biased, and a nonzero $c\in\F_3^n$, computable in time $n^{O_k(1)}$, with the following properties. For any $2k$ words $x_1,\ldots,x_{2k}$ in the support of $V$, we have $c\cdot(x_1\oplus\cdots\oplus x_{2k})=0$ in $\F_3$. Moreover, $\Pr[c\cdot\U_n=0]\to1/3$ as $n\to\infty$.
\end{appendixlemma}

Lee and Viola~\cite[Sections~2.5 and~2.6]{lv} obtain a many-copy relation by bounding the ternary rank of the XOR of an almost $O(\log n)$-wise independent source and a source built from squares of sums modulo three over the sets of a combinatorial design of polynomial size. We use design sets of constant size $t$. Then every parity of the outputs is a binary polynomial of constant degree in the raw bits, so a bounded-degree generator can replace their uniform input tape. The new ingredient is the bias estimate for these constant-size sets.

\begin{proof}
Put $h=16k$, $s=h(h+1)$ and choose a fixed integer $t>s+h+2$. Let $R$ be the least power of two at least $\max(t,n^{1/(h+1)})$. Take $n$ distinct polynomials of degree at most $h$ over $\F_R$, as in the designs of Nisan and Wigderson~\cite{nw}. Their graphs on the same $t$ distinct field elements give $t$-element sets $E_1,\ldots,E_n$ in a set of $D'=tR$ sites. Any two meet in at most $h$ sites. On fair bits $v$ at those sites set $B_j=(\sum_{i\in E_j}v_i)^2\bmod3$. We first bound every parity $\prod_{j\in I}(-1)^{B_j}$ with $|I|>K$, where $K=(\log n)^{O_k(1)}$ is specified below.

For $t-h\le b\le t$ and $z\in\F_3$, the Boolean function $g_z(x)=1_{\wt(x)+z\ne0\bmod3}$ on $b$ bits has binary degree at least $b-1$. To see this, the coefficient of a monomial on $j$ sites in its binary multilinear form is the $j$th finite difference at zero of the weight sequence $H(i)=1_{i+z\ne0\bmod3}$, over $\F_2$. If $\mathcal S$ denotes the shift $(\mathcal SH)(i)=H(i+1)$, then $H+\mathcal SH+\mathcal S^2H=0$ over $\F_2$, because exactly two of three consecutive integers are nonzero modulo three after adding $z$. Hence $(1+\mathcal S)^j\equiv\mathcal S^{2j}$ on $H$, and the coefficient is $((1+\mathcal S)^jH)(0)=H(2j)$. At least one of $j=b-1,b$ gives a one.

For these signs $f=(-1)^{g_z}$, the $2^{s+1}$st power of $\|f\|_{U^{s+1}}$ is the average product of $f$ on an additive cube with a uniform base point and $s+1$ independent uniform directions. Since $\deg g_z>s$, taking $s+1$ coordinate differences along variables in a highest-degree monomial gives a nonzero derivative. Thus at least one cube has product $-1$. Each specified cube has probability at least $2^{-t(s+2)}$, so the norm is at most the effective constant $\rho_*=(1-2^{1-t(s+2)})^{1/2^{s+1}}<1$. The norm bounds the absolute correlation with a binary polynomial phase of degree at most $s$ and multiplies over disjoint sets of variables~\cite[Definition~2.2, Lemma~2.3 and Fact~2.7]{vw}.

Put $\gamma=1/(32k)$, take $r=C_k\lceil\log n\rceil$ for a fixed integer $C_k$ large enough that $\rho_*^r\le n^{-\gamma}$, and set $L=\lceil 2t^{2t}r^{h+2}\rceil$, $K=t!L^t$. Let $|I|>K$. Among the distinct sets $E_j$, $j\in I$, the sunflower lemma~\cite[proof of Theorem~III]{erdosrado}, which applies to more than $t!(L-1)^t$ distinct sets of size $t$, supplies $L$ sets with the same pairwise intersection. Removing their common core leaves disjoint petals, each of size at least $t-h$. Choose $r$ petals uniformly without replacement. At most $(tL)^{h+1}$ of the sets $E_1,\ldots,E_n$ outside the sunflower meet the whole petal union in at least $h+1$ sites, since $h+1$ sites determine at most one set. For any one such set to meet the chosen union in more than $s$ sites it must hit at least $h+2$ chosen petals; each petal meets it in at most $h$ sites. The probability is at most $\binom{t}{h+2}(r/L)^{h+2}$, since the set meets at most $t$ petals and the chance of selecting any fixed $h+2$ of them is at most $(r/L)^{h+2}$. The union bound is at most $t^{2h+3}r^{h+2}/L<1$. Fix a selection with no such event.

Fix the inputs outside the selected petals. The selected sets contribute a product of $r$ signs $(-1)^{g_z}$ on disjoint variables. Every other tested set sees at most $s$ unfixed sites and hence contributes the phase of a binary polynomial of degree at most $s$. Their product is again a phase of degree at most $s$, since the exponents add over $\F_2$. The norm bound on the product of the $r$ selected signs therefore bounds the conditional mean of the tested parity by $\rho_*^r$ in modulus. Averaging over the fixed inputs gives the dense-parity bound on fair bits. Before any fixing, each parity of the $B_j$ is a binary phase of degree at most $t$ on the raw bits. Use Viola's degree-$t$ generator~\cite[Theorem~2]{viola} with phase accuracy $n^{-\gamma}$. This gives dense-parity bias at most $2n^{-\gamma}$ with $O_k(\log n)$ seed bits.

Independently, give the $n$ coordinates distinct labels $u_j$ in $\F_{2^e}$, $e=\lceil\log_2(n+1)\rceil$. Represent $(1,u_j,\ldots,u_j^{K-1})$ by a binary column of length $eK$ and let $C_j$ be its binary inner product with one common $n^{-\gamma}$-biased trace word, as in the composition of Naor and Naor~\cite{nn}. Vandermonde independence makes every nonempty sum of at most $K$ columns nonzero. Every such parity of $C$ therefore has bias at most $n^{-\gamma}$. The trace construction has at most $O((eK n^\gamma)^2)=n^{2\gamma+o(1)}$ possible outputs. Since $B,C$ are independent, each parity mean on $V=B\oplus C$ is the product of the corresponding means. Thus the bound for $C$ handles masks of size at most $K$ and the bound for $B$ handles larger masks. The generators for $B,C$ use field operations and at most $t$ raw-bit queries per coordinate of $B$, or $eK$ trace coordinates per coordinate of $C$, so both are evaluable in time $n^{O_k(1)}$.

For a bit word $x$, write $\sigma(x)_j=1-2x_j$ in $\F_3$. The span of the vectors $\sigma(B)$ over all seeds has dimension at most $1+D'+D'^2$, since each coordinate of $\sigma(B)$ is a polynomial of degree at most two over $\F_3$ in the same $D'$ raw bits. The span of $\sigma(C)$ has dimension at most its support size. Signs multiply coordinatewise under XOR, so the span of $\sigma(V)$ has dimension at most $J=n^{2/(h+1)+2\gamma+o(1)}$. All $2k$-fold XORs of support words of $V$, viewed as vectors in $\F_3^n$, therefore span a space of dimension at most $1+J^{2k}$: multiply $2k$ basis elements coordinatewise and use $x=(\mathbf1-\sigma(x))/2$. Since $J^{2k}=n^{4k/(16k+1)+1/8+o(1)}=o(n)$, this dimension is less than $n$, and some nonzero $c\in\F_3^n$ is orthogonal to all these words. Enumerating the $n^{O_k(1)}$ tuples of $2k$ seeds and using Gaussian elimination over $\F_3$ finds such a $c$ in time $n^{O_k(1)}$.

If $w$ is the number of nonzero coefficients of $c$, the fair phase $\omega^{c\cdot x}$ has mean of modulus $2^{-w}$ and binary Fourier coefficient mass $((1+\sqrt3)/2)^w$. On the $2k$-fold XOR its mean is one and every nontrivial parity mean has modulus at most $(2n^{-\gamma})^{2k}$. Hence
\[
 1-2^{-w}\le (2n^{-\gamma})^{2k}\big((1+\sqrt3)/2\big)^w .
\]
Thus $w=\Omega_k(\log n)$, and ternary Fourier inversion puts the fair zero probability within $2^{1-w}/3$ of $1/3$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:different}, first part}\label{sec:different-proof}

Use the reflection program $B_{n,m}$ of Section~\ref{sec:existence}. Let $A$ be the set of words with $\wt(z)\equiv0\pmod3$, where $z$ is the decoded word, and let $E$ be the subspace on which all block parities are even. Padding is unrestricted in both sets. Since XOR with $E$ preserves the block parities, $A\oplus E=A$. It suffices to construct the first generator inside $A$ and the second inside $E$.

\paragraph{The two uniform laws.}

Write $\rho=\sqrt3/2$. We first analyze the uniform laws on $A$ and $E$.

\emph{Binary tests on $A$.}
Fix a nonconstant binary character $(-1)^{a'\cdot x}$ of the physical bits. Its expectation under the uniform law on $A$ vanishes if $a'$ contains a padding position, since that bit is uniform and independent of the rest. It also vanishes if $a'$ contains some but not all positions of some block: flipping one selected and one unselected bit of that block is a bijection of $A$ that preserves every block parity and reverses the sign of the character. In the remaining case the character is a product of whole-block parities $(-1)^{y_i}$, $i\in J$, with $J\ne\varnothing$, which is a nonconstant character $(-1)^{a\cdot z}$ of the decoded word $z$ because $y\mapsto z$ is invertible. Under the uniform law on $A$, the decoded word is uniform on $\{z:\wt(z)\equiv0\bmod3\}$, so the expectation equals $\E[\mathbf1_{\{\wt(z)\equiv0\bmod3\}}(-1)^{a\cdot z}]/p_n$ with $z$ uniform. Expand the indicator as $(1+\omega^{\wt(z)}+\omega^{2\wt(z)})/3$. For such a character the constant term of the residue filter has zero expectation under fair $z$. Each of the two other terms factors over $z_i$. Each factor is $(1+\omega^j)/2$ or $(1-\omega^j)/2$ for $j=1,2$ and has absolute value at most $\rho$. Using $p_n\ge(1-2^{1-n})/3$ from \eqref{eq:pn}, we obtain
\begin{equation}\label{eq:binary-ideal}
 \big|\E_{x\in A}(-1)^{a'\cdot x}\big|
 \le \frac{2\rho^n}{1-2^{1-n}}
 \quad (a'\ne0,\ n\ge2).
\end{equation}
The latent weight slice is a standard example of small bias at a fixed weight residue~\cite[Section~2.6]{svw}.

\emph{Ternary tests on $E$.}
On a single block with test coefficients $c_1,\ldots,c_m\in\F_3$, put
\[
 U_c=\prod_{j=1}^m\frac{1+\omega^{c_j}}2,\qquad
 V_c=\prod_{j=1}^m\frac{1-\omega^{c_j}}2.
\]
The fair expectation of $\omega^{\sum_j c_j x_j}$ is $U_c$. The expectation under uniform even parity is $U_c+V_c$ because the conditional density relative to fair bits is $1+(-1)^{\sum_j x_j}$. Their difference is bounded by $\rho^m$, including when some $c_j=0$. Multiply over the independent blocks and padding. The fair and conditioned block expectations have absolute value at most one, so replacing the $n$ factors one by one bounds the phase discrepancy by $n\rho^m$. Apply the same bound to the coefficients $2c$. Fourier inversion gives
\begin{equation}\label{eq:ternary-ideal}
 \big|\Pr_{v\in E}[c\cdot v=u]-\Pr[c\cdot\U_N=u]\big|
 \le \frac{2n}{3}\rho^m .
\end{equation}

\paragraph{Parameters.}
For the first part take
\[
 b=\lceil\log_2(1/\delta)\rceil+8,\quad
 \eta=2^{-b},\quad n=8b,\quad
 m=64\big(b+\lceil\log_2(2n)\rceil\big).
\]
Then $\eta\le\delta/256$. Since $\rho^8<1/2$, we have $\rho^n\le\eta$ and $n\rho^m\le n2^{-m/8}\le\eta$. The right side of \eqref{eq:binary-ideal} is therefore at most $4\eta$. Since $b\ge9$, we have $\lceil\log_2(2n)\rceil\le b$ and $nm\le1024b^2$. With $c_0=1/128$, the range $\delta\ge2^{-\sqrt N/128}$ gives $b\le\sqrt N/128+9\le\sqrt N/64$ once $\sqrt N\ge1152$, so $nm\le1024b^2\le N/4$. The tag in the explicit construction below uses $O(\log N+b)$ further positions and fits in the remaining space.

\paragraph{The first generator.}

Let $J$ be the number of length-$n$ binary words of weight zero modulo three. Enumerate those words in lexicographic order and apply the indexing rule with $n+b+2$ fair bits. Every seed gives a valid word $z$, and its law is within $\eta$ in total variation of the uniform law on that slice. Form $y_i=z_i\oplus z_{i+1}$. Independently generate a binary $\eta$-biased vector planned for $N$ output bits, using the trace construction in Section~\ref{sec:fields}. Use $m-1$ of its coordinates as the free bits in each block and set the last bit to the XOR of the free bits with $y_i$. Use fresh coordinates of the same vector for ordinary padding. Reserve the final positions for the tag below.

For any nontrivial parity of this core, fix $y$. If the parity involves a nonzero linear form of the free and ordinary padding bits, small bias bounds its mean in absolute value by $\eta$ for every $y$. Otherwise the parity selects whole blocks only and gives a nontrivial character of $y$, or equivalently of $z$. By \eqref{eq:binary-ideal} and the indexing error its expectation has absolute value at most $4\eta+2\eta$. Thus the core, denoted $F(s)$, has bias at most $6\eta$. The slice enumeration takes $2^{O(n)}$ time and $O(n+b)$ workspace.

The core seed has $a=n+b+2+2(\lceil\log N\rceil+b+1)$ bits by planning the binary generator for length $N$. In particular $a\ge b$, and the value of $a$ is independent of the actual padding length. Reserve the last $2a$ positions for the injective tag of Lemma~\ref{lem:tag}, form the core of length $N-2a$, and append the tag itself. Here $G_1$ only needs to fool binary characters, so the character bound of Lemma~\ref{lem:tag} applies directly. A nontrivial character trivial on the tag has mean bounded by $6\eta$ from the core. For a nontrivial tag character, the lemma with the core character as multiplier bounds the mean by $3\cdot2^{-a}\le3\eta$. Thus $G_1$ is $\delta$-biased and is uniform on its image by injectivity. Its support lies in $A$ because the program ignores the tag.

\paragraph{The second generator.}\label{sec:even}

Put $D=N-n$. Use a binary latent word of length $D$ and the following $\F_2$-linear map $K:\{0,1\}^D\to\{0,1\}^N$. For each block, assign $m-1$ latent bits $v_1,\ldots,v_{m-1}$ and put $v_0=v_m=0$. Emit the $m$ bits
\[
 v_{j-1}\oplus v_j \qquad (1\le j\le m).
\]
Copy the remaining latent bits directly into padding. All block parities are even because the internal $v_j$ occur twice. Conversely $v_j$ is the XOR of the first $j$ outputs of its block. Thus $K$ is a bijection from the latent cube to $E$, and a fair latent word produces the uniform law on $E$.

A physical linear form composed with $K$ is quadratic in the latent bits, since $u\oplus v=u+v-2uv$. A bit generator for quadratic polynomials modulo three would therefore suffice by \eqref{eq:ternary-ideal}. For the stated workspace bound we use Viola's prime-field theorem and the sparse-versus-dense split for modular sums~\cite[Section~5]{mz},~\cite[Section~3 and Lemma~9]{lrtv}.

\paragraph{Latent source.}
Let $Y$ be the sum in $\F_3^D$ of four independent $\beta$-biased vectors. Let $V$ be an independent binary $\nu$-biased vector of length $D$. Define $G_2=K(Y^2\oplus V)$ with coordinatewise squares, which are bits. Take
\[
 \beta=(\eta/16)^8,\qquad \nu=\eta\,2^{-\lceil m/2\rceil}.
\]
The sum $Y$ of four independent ternary $\beta$-biased vectors fools every phase $\omega^{P}$ with $P$ a polynomial of degree at most four over $\F_3$: $|\E\,\omega^{P(Y)}-\E\,\omega^{P(Y^*)}|\le16\beta^{1/8}=\eta$, where $Y^*$ is uniform on $\F_3^{N-n}$. This is Viola's theorem~\cite[Theorem~2 and Section~4]{viola}. It also follows from the ternary version of \eqref{eq:poly-derivative}: a single $\beta$-biased vector fools linear phases with error $\beta$, and for a polynomial $P$ of degree $e$ the product $\omega^{P(x+y)-P(x+y')}$ is a phase of degree at most $e-1$ in $x$. Three applications of the recurrence $\epsilon\mapsto(4\epsilon+\beta^2)^{1/2}$ give successive upper bounds $3\beta^{1/2}$, $4\beta^{1/4}$, and $5\beta^{1/8}$, all with $\beta\le1$. The trace generators from Section~\ref{sec:fields} supply the four vectors and $V$ with $O(\log(N/\delta))$ seed bits in total. The output support is contained in $E$ for every seed.

\paragraph{Sparse coefficients.}
Fix $c\in\F_3^N$ with $s<m$ nonzero coordinates and fix $Y$. Any proper subset of an even-parity block is uniform under the uniform law on that block. Across blocks and padding the selected physical coordinates are therefore independent fair bits under $K(Y^2\oplus\U_D)$. The phase $\omega^{c\cdot K(Y^2\oplus V)}$ depends on $s$ affine binary forms. Expand its function on $\{0,1\}^s$ into binary characters. Its Fourier coefficient mass is at most $2^{s/2}$ by Parseval and Cauchy--Schwarz since its modulus is one. Substituting affine forms preserves this upper bound on coefficient mass. Replacing the fair mask by $V$ changes the expectation by at most $\nu 2^{s/2}\le\eta$. Thus the generated phase differs from the physical fair-bit phase by at most $\eta$ in this case.

\paragraph{Dense coefficients.}
Now assume $s\ge m$ and fix $V$. In the exponent of $\omega^{c\cdot K(Y^2\oplus V)}$, write the latent bits as $B_j=Y_j^2$. XOR by a fixed mask complements selected $B_j$, and each output of $K$ is linear or quadratic in these bits over $\F_3$. The exponent is a polynomial of degree at most four in the ternary variables $Y_j$. In a block with $e>0$ nonzero coefficients at \emph{internal} output positions $2,\ldots,m-1$, each such position supplies one nonzero mixed term $B_{j-1}B_j$, with coefficient $\pm2c_j$. No other position produces the same mixed term. Greedily choose at least $e/3$ of those edges with indices separated by at least three, by taking the first available edge and removing at most two later edges each time. Their endpoints are disjoint and no mixed term joins two selected pairs. The support in that block is at most $e+2\le3e$. A block with no internal nonzero coefficient contributes independent unary terms at its supported endpoints because $m\ge3$. Supported padding positions are also unary. It follows that one can select at least $s/9$ pair or unary cells overall.

For a uniform ternary vector, condition on the variables outside these cells. The remaining cells are independent, and the exponent is a sum of cell terms plus a constant. For a unary cell with nonzero coefficient, its phase mean has modulus $|1/3+(2/3)\omega|=1/\sqrt3$. In a pair cell the exponent has the form $\alpha B+\lambda C+\mu BC+$ constant with $\mu\ne0$, where $B,C$ are independent bits with probability $2/3$ of being one. For at least one of the two values of $B$, the coefficient $\lambda+\mu B$ of $C$ is nonzero. That value has probability at least $1/3$. Averaging first over $C$ therefore bounds the modulus by $1-(1-1/\sqrt3)/3<7/8$. Applying these bounds to all selected cells gives $(7/8)^{s/9}$ for the phase with a uniform ternary vector. Since the exponent is a polynomial of degree at most four in the ternary variables, replacing that vector by $Y$ adds at most $\eta$ by the bound in the paragraph on the latent source, uniformly in the fixed mask $V$.

The corresponding phase on independent fair physical bits has modulus $2^{-s}$. Hence the dense-case discrepancy is bounded by
\[
 (7/8)^{s/9}+\eta+2^{-s} \le 3\eta.
\]
Here $s\ge m\ge64b$ and $64\log(8/7)/9>1$, so both $(7/8)^{s/9}$ and $2^{-s}$ are at most $\eta$. The same sparse and dense bounds apply to the test with coefficients $2c$. Fourier inversion in \eqref{eq:pbg} bounds each residue discrepancy by $2\eta<\delta$.

\paragraph{Uniform resources.}
Use the larger of the two seed lengths for both maps, letting the shorter map ignore the extra bits. Each original seed for that map then has the same number of extensions, so its output law is unchanged. A coordinate of either generator is computed by reading the relevant seed bits, doing field arithmetic and, for a block's closing parity in $G_1$, recomputing its free coordinates one at a time. The field sizes and all enumeration lengths are polynomial in $N,1/\delta$, since their logarithms are $O(\log N+b)$ and $m,n=O(b)$ with the above parameters. The computations store only a constant number of counters and field elements of $O(\log N+b)$ bits. Together with $A\oplus E=A$ and \eqref{eq:pn}, this proves the first part of Theorem~\ref{thm:different}.

\paragraph{Precision limit for these supports.}
Any $\delta$-biased law supported on $A$ induces a $\delta$-biased law on $z$, since the map from physical bits to $z$ is surjective and binary linear. The phase $\omega^{\wt(z)}$ has expectation one on $A$ and expectation of modulus $2^{-n}$ on fair $z$. Its binary Fourier coefficient mass is $((1+\sqrt3)/2)^n$, by taking the product of the single-bit expansions. Hence
\[
 1-2^{-n}\le\delta\,((1+\sqrt3)/2)^n.
\]
For a law supported on $E$ that satisfies \eqref{eq:pbg}, consider any one block and write $(-1)^x=\alpha\omega^x+\overline{\alpha}\omega^{-x}$ for $x\in\{0,1\}$, where $\alpha=1/2+i/(2\sqrt3)$. Multiplying over the $m$ positions expresses the block parity as a linear combination of ternary linear phases with total coefficient mass $(2/\sqrt3)^m$. Each such phase has discrepancy at most $3\delta$ by \eqref{eq:pbg}. The block parity itself has discrepancy one, so $1\le 3\delta(2/\sqrt3)^m$. Together these bounds give $n,m=\Omega(\log(1/\delta))$ as $\delta$ tends to zero. Because $nm\le N$, these two bounds imply $\log(1/\delta)=O(\sqrt N)$ for this pair of support constraints.

\subsection{Proof of Theorem~\ref{thm:different}, second part}\label{sec:different-poly}

Fix $d\ge1$ and $q\ge2$, and put $M=\operatorname{lcm}(6,q)$ and $k=d+1$. We strengthen the test guarantee of the source supported on $A$ to fool all polynomials of degree at most $d$ over $\mathbb Z_M$. Independence and invariance under a fixed XOR will transfer that guarantee to the XOR with the source on $E$. Use blocks of length $m\ge k$.

\begin{appendixlemma}\label{lem:box}
Fix integers $d\ge1,M\ge2$, and put $k=d+1$. Let $n\ge1$, $m\ge k$ and $nm\le N$, and let $z(x)$ be the decoded word of Section~\ref{sec:existence}. Put $\theta_k=(1-3/2^{k+1})^{1/2^k}$. For every polynomial $P$ of degree at most $d$ over $\mathbb Z_M$, every $j\in\{1,2\}$ and uniform $X\in\{0,1\}^N$,
\[
 \left|\E\left[\omega^{j\wt(z(X))}e_M(P(X))\right]\right|
 \le \theta_k^n .
\]
\end{appendixlemma}

\begin{proof}
Assign the positions to $k$ parties so that each party receives at least one position of every block, and assign the padding positions arbitrarily. Let $X^{(i)}$ be the bits of party $i$; these are independent and uniform. Let $w^{(i)}\in\{0,1\}^n$ record the parities of the bits of party $i$ within each block. The block parity vector is $w^{(1)}\oplus\cdots\oplus w^{(k)}$. Since the map $y\mapsto z$ is an $\F_2$-linear bijection $R$, we get $z=Rw^{(1)}\oplus\cdots\oplus Rw^{(k)}$. Each $Rw^{(i)}$ is uniform on $\{0,1\}^n$ and depends only on $X^{(i)}$. Since $\deg P\le d<k$, each monomial of $P$ misses at least one party. Grouping the factors of $e_M(P)$ accordingly gives $e_M(P)=\prod_{i=1}^kg_i$ with $|g_i|=1$ and $g_i$ independent of $X^{(i)}$. Let $F=\omega^{j\wt(z)}$, viewed as a function of $(X^{(1)},\ldots,X^{(k)})$. The box inequality in Appendix~\ref{sec:poly-tools} bounds the correlation by $R_k(F)^{1/2^k}$. In this box average each input $X^{(i)}$ appears only through $Rw^{(i)}$, so its two copies can be replaced by two independent uniform $n$-bit words. Write $\zeta_i$ for a uniform word in this reduced representation. Then $F=\prod_{c=1}^n\omega^{j(\zeta_{1,c}\oplus\cdots\oplus\zeta_{k,c})}$, and the expression factors over the $n$ coordinates $c$.

For one coordinate, let $\beta_i^{(0)},\beta_i^{(1)}$ be the two independent bits of party $i$. If $\beta_i^{(0)}=\beta_i^{(1)}$ for some $i$, the corners pair off along direction $i$ with equal values and opposite conjugations, and the product is $1$. Otherwise $\beta_1^{(\epsilon_1)}\oplus\cdots\oplus\beta_k^{(\epsilon_k)}=\beta\oplus(|\epsilon|\bmod2)$ with $\beta=\bigoplus_i\beta_i^{(0)}$, so the exponent is $j\sum_\epsilon(-1)^{|\epsilon|}(\beta\oplus|\epsilon|)$. This equals $j2^{k-1}$ if $\beta=1$ and $-j2^{k-1}$ if $\beta=0$. The two cases are equally likely, and $j2^{k-1}\not\equiv0\pmod3$, so the mean of the product on this event is $\cos(2\pi/3)=-1/2$. The event has probability $2^{-k}$, so the one-coordinate mean is $1-2^{-k}\cdot\frac32=1-3/2^{k+1}$. Multiplying over the $n$ coordinates and taking the $2^k$th root proves the lemma. This calculation adapts the box-norm method for modular generalized inner product~\cite[Fact~3.7 and Theorem~3.17]{vw}. The generalized inner product uses AND as its inner operation. The decoded word here combines the parties' bits by XOR.
\end{proof}

Let $X_A$ be uniform on $A$. Since $1_A=(1+\omega^{\wt(z)}+\omega^{2\wt(z)})/3$ and $\Pr[X\in A]=p_n$,
\[
 \E\,e_M(P(X_A))=\frac{\E\,e_M(P(X))+\E[\omega^{\wt(z)}e_M(P(X))]+\E[\omega^{2\wt(z)}e_M(P(X))]}{3p_n}
\]
for uniform $X$. By Lemma~\ref{lem:box} and \eqref{eq:pn}, the phase discrepancy of $e_M(P)$ on $X_A$ is at most $(|1-3p_n|+2\theta_k^n)/(3p_n)\le(2^{1-n}+2\theta_k^n)/(3p_n)$. This applies to every multiple $jP$, so by Fourier inversion the laws of $P(X_A)$ and $P(\U_N)$ are within $(M-1)(2^{1-n}+2\theta_k^n)/(6p_n)$ in total variation. Taking $n$ at least a sufficiently large constant (depending on $d$ and $q$) times $\log(2/\delta)$ makes this at most $\delta/8$.

To implement this law, sample $z$ from the slice $\{z:\wt(z)\equiv0\bmod3\}$ by dyadic indexing within total variation $\tau$, form $y_i=z_i\oplus z_{i+1}$, fill the fibers with the tape of Section~\ref{sec:poly-tools} at modulus $M$, and add the field-product tag. The indexing and tape errors cost at most $\tau$ each in total variation on the tested residues, and the tag costs at most $\tau$ in phase, hence at most $(M-1)\tau/2$ in total variation. The tag makes the map injective, and the output lies in $A$ because the program ignores the tag positions. Take $\tau=\delta/(8M)$. The total error on each residue law is at most $\delta/8+2\tau+(M-1)\tau/2\le\delta/2$. The seed length is $O_{d,q}(\log(N/\delta))$.

Use this generator for $G_1$. Its residue error $\delta/2$ modulo $M$ gives binary bias at most $\delta$ by reduction modulo two. Set $b$ and $\eta$ as in Section~\ref{sec:different-proof}. Take $n=C_{d,q}b$ for a fixed integer $C_{d,q}\ge8$ large enough for the conditioning bound, and $m=\max\{d+1,\,64(b+\lceil\log(2n)\rceil)\}$. Reuse the second generator of Appendix~\ref{sec:different-proof} with these parameters. Its sparse and dense phase estimates require $m\ge3$ and $m\ge64b$, so the same construction supported on $E$ satisfies \eqref{eq:pbg}. The $nm=O_{d,q}(\log^2(2/\delta))$ active bits and the tag fit for $\delta\ge2^{-c'_{d,q}\sqrt N}$ with small enough $c'_{d,q}$.

Both seed lengths are $O_{d,q}(\log(N/\delta))$. The slice indexing takes $2^{O(n)}$ time, and the tape and tag have polynomial evaluation cost, so $G_1$ is explicit. The evaluation argument for $G_2$ applies since $n,m=O_{d,q}(\log(2/\delta))$. Use the larger seed length for both maps, with unused seed bits in the shorter map. Every cross-pair XOR lies in $A\oplus E=A$. Conditioning on $S_2$ transfers the polynomial guarantee from $G_1(S_1)$ to the XOR by the fixed-translate argument in Appendix~\ref{sec:poly-tools}. Reduction modulo $q$ and $6$ gives the remaining guarantees. \\

\end{document}